\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Positions and residues of quadratic roots modulo primes},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathbb H}
\newcommand{\TT}{\mathbb T}
\newcommand{\Sl}{\mathrm{SL}_2}
\newcommand{\Ps}{\mathrm{PSL}_2}

\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\N}{\mathrm N}
\newcommand{\Lp}{\mathcal L}

\newcommand{\Sz}{\mathcal S}
\newcommand{\Rx}{\mathcal R}

\newcommand{\Gf}{\mathcal G}
\newcommand{\calC}{\mathcal C}
\newcommand{\Bstar}{\mathcal B}
\newcommand{\Dop}{\mathcal D}
\newcommand{\qset}{\mathcal Q}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}

\begin{document}
\begin{center}
{\LARGE\bfseries Positions and residues of quadratic roots\\[3pt]
modulo primes\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
We count roots $0\le n<p$ of a fixed irreducible quadratic
polynomial modulo primes $N<p\le2N$. Record a size interval
and residue for $p$, and the narrow class and sector of the
corresponding ideal. Given these data, the interval containing
$n/p$ and the residue of $n$ have, on average, the joint law
of independent uniform samples. With at most $Y$ intervals
in each partition and common residue modulus $q\le Y$, the
total variation error is $O(\log(Y\log N)/\log N)$.
This tends to zero for every $Y=N^{o(1)}$. We treat real
and imaginary quadratic orders.

The proof uses separate coefficients on the roots of both
factors of a modulus. Counting returns of projective points
and testing angular modes against a spherical vector give
logarithmic losses in the sieve inputs. A second application
reduces the Liouville or M\"obius sum on quadratic values
to three factors below the square root, with error
$O(N(\log\log N)^3/(\log N)^2)$. The resulting cancellation
problem remains open.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.11em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Two coordinates of a root}\label{sec:question}

The two roots of $n^2+1$ modulo $13$ are $5$ and $8$.
To the first attach the point $5/13$ and the ideal
\[
             (13,5-i)=(3+2i)\qquad\text{in }\Z[i].
\]
Indeed $5-i=(3+2i)(1-i)$. The second root gives the
reflected point and the conjugate ideal. As the prime varies,
what distribution of points do we see if we keep only those
generators whose argument, taken modulo $\pi/2$, lies in a
given interval? Musicantov and Zehavi \cite{MZ} proved
equidistribution in this setting. We give a quantitative
version in which there can be several ideal classes and in
which the sector can also be taken in a real quadratic field.

\subsect{The coordinates}
Fix throughout
\[
    P(x)=Ax^2+Bx+C\in\Z[x],\quad A>0,\quad
    \Delta=B^2-4AC\ \text{not a square}.
\]
Write $\omega=(-B+\sqrt\Delta)/2$ and $\OO=\Z[\omega]$,
using the positive real or positive imaginary square root.
We use invertible ideals of this order. A root $n$ modulo
$k$ with $(k,2A\Delta)=1$ gives the ideal
\begin{equation}\label{eq:rootideal}
     \ra(k,n)=(k,An-\omega),\qquad \N\ra(k,n)=k .
\end{equation}
The quotient map is evaluation at $An$ modulo $k$, since
$(An)^2+BAn+AC=A P(n)$. This also explains the factor
$A$ in the definition.

Write $\TT=\R/\Z$, with total length one. Choose a representative
$\rb$ in each narrow class of $\OO$. For $\ra=\xi\rb$ define
a coordinate $\vartheta(\ra)\in\TT$ within the class as follows.
In the imaginary case take the argument of $\xi$ divided by
$2\pi/|\OO^\times|$. In the real case take $\xi$ totally positive.
With $\epsilon>1$ the first embedding of a generator of the
totally positive units, take
\[
              \vartheta(\ra)=
   \frac{\log(\xi^{(1)}/\xi^{(2)})}{2\log\epsilon}\pmod 1.
\]
Changing the generator preserves the coordinate, and changing
$\rb$ translates the circle. An interval in this coordinate
will be called a sector. Write $h^+$ for the number of narrow
classes.

\subsect{Conditioning on finitely many observations}
Take all the pairs $(p,n)$ with $N<p\le2N$ prime,
$0\le n<p$ and $p\mid P(n)$. Give the pairs equal mass.
Let $2\le Y\le N$ and $1\le q\le Y$ be an integer modulus.
Choose three partitions into at most $Y$ intervals each,
of $(1,2]$ for $p/N$, of $\TT$ for the angle, and of
$\TT$ for $n/p$. Use half-open arcs at shared endpoints.
Record the label
\[
  a=\big(\text{interval of }p/N,\ p\bmod q,\
       \text{narrow class of }\ra(p,n),\
       \text{interval of }\vartheta(\ra(p,n))\big).
\]
Let $M_a$ count its occurrences and $M_{a,I,r}$ the
occurrences with $n/p$ in interval $I$ of the last partition
and $n\equiv r\bmod q$.

\begin{thm}\label{th:cells}
Uniformly in these choices,
\begin{equation}\label{eq:cells}
       \sum_{a,I,r}\abs{M_{a,I,r}-\frac{|I|}{q}M_a}
           \ll_P \frac{N\log(Y\log N)}{(\log N)^2}.
\end{equation}
\end{thm}

In the comparison law the label has exactly its observed
distribution. Given that label, draw an independent uniform
point of $\TT$ and, independently, a uniform residue modulo
$q$, recording
the interval of the point. The left side divided by twice
the number of pairs is the total variation distance from
this law. Equivalently it is the average, with weights
proportional to $M_a$, of the conditional distances at
nonempty labels. There are asymptotically $N/\log N$ pairs
by the fixed-modulus prime number theorem applied to
$\rho(p)=1+\chi(p)$ at good primes, where $\rho$ counts
roots and $\chi$ is the quadratic character of the field.
Thus one can take, for example,
$Y=\exp(\sqrt{\log N})$ and the distance is
$O_P(1/\sqrt{\log N})$. The conclusion is about the
discretised observations. It gives no relative error for
a single label of arbitrarily small probability.

For a fixed sector the marginal count can be evaluated as well.

\begin{thm}\label{th:prime}
For a narrow class $\calC$ and two arcs $I,J$ of $\TT$, count
pairs $(p,n)$ with $N<p\le2N$ prime, $0\le n<p$,
$p\mid P(n)$ and
\[
      n/p\in I,\qquad \ra(p,n)\in\calC,\qquad
                   \vartheta(\ra(p,n))\in J .
\]
For $N$ sufficiently large the count is
\begin{equation}\label{eq:prime}
       \frac{|I|\,|J|}{h^+}\int_N^{2N}\frac{\dd t}{\log t}
          +O_P\left(\frac{N\log\log N}{(\log N)^2}\right)
\end{equation}
uniformly in the arcs, the class and its representative.
\end{thm}

For instance the main term is asymptotic to the count whenever
$|I||J|\log N/\log\log N\to\infty$. The two roots at one prime
can be tied by an exact reflection, as at $13$. We count a
root together with its own direction. A version for integer
moduli in which one may also record the Liouville sign and
squarefreeness appears in Corollary~\ref{cor:signedcells}.

\subsect{A second use of the sieve}
If the modulus is composite, we can ask how the position of
a root varies with the signs of its prime factors. One
application concerns the Liouville function $\lambda$ and the
M\"obius function $\mu$ on the values of $P$ itself. For
$f\in\{\lambda,\mu\}$ put
\[
    T_f(v)=\sum_{\substack{abc=v\\a,b,c\le\sqrt v}}
                              f(a)\mu(c),
\]
with positive ordered factors. At $21^2+1=442=2\cdot13\cdot17$
the six orderings give $T_\lambda(442)=6$. At $17^2+1=290$
the factor $29$ makes the sum empty.

\begin{thm}\label{th:sign}
For any interval $\mathcal I\subset[X,2X]$,
\begin{equation}\label{eq:sign}
     \sum_{n\in\mathcal I} f(P(n))
        =-\sum_{n\in\mathcal I}T_f(P(n))
             +O_P\left(\frac{X(\log\log X)^3}{(\log X)^2}\right).
\end{equation}
\end{thm}

Thus for $n^2+1$ the assertion of a mean of zero is equivalent
to cancellation up to $o(X)$ in the sum of
$f(a)\mu(c)$ on $abc=n^2+1$ with $a,b,c\le n$.
The term from a value having a prime divisor above its square
root disappears on the right. The other values can have large
multiplicities. There is no inference of a mean of zero from
the restriction alone.

\subsect{Background}
Duke, Friedlander and Iwaniec \cite{DFI} proved the
prime-modulus theorem for negative discriminant, and
T\'oth \cite{Toth} proved it for positive discriminant.
For negative discriminant Homma \cite{Homma} gave a
discrepancy bound $O_{P,\eta}((\log N)^{-\eta})$ for each
$\eta<8/9$, normalised by $\pi(N)$ over primes up to $N$,
as stated in \cite[Theorem 2.1]{RSZ}. For estimates along
multiples of a prescribed divisor see Ngo \cite{Ngo}.
Musicantov and Zehavi
\cite[Theorem 1.2]{MZ} retained the direction for $x^2+1$.
Our aim in \eqref{eq:prime} is to retain this information in
each narrow class for either signature, with a single error
valid for moving rectangles.

For all primitive ideals ordered by norm there is a separate
history of joint distribution in the real case. See Hejhal
\cite{Hejhal}, Marklof and Welsh \cite[Proposition 3.5]{MW}
and the discussion in Krishnan \cite{Krishnan}. In particular
\cite[Theorem 2]{Krishnan} gives a power saving in each
narrow class of $\Z[\sqrt D]$ for squarefree $D>1$,
$D\not\equiv1\bmod4$, with no primality condition.

For the passage to primes we use
the idea of the sieve in \cite{DFI}. The analysis of Ford and
Maynard \cite[Theorems 2.4 and 2.5]{FordMay} explains the
importance of a pointwise bound on products of two primes near
the square root. Section~\ref{sec:primes} also gives an
application of the summed error to the least common multiple of
quadratic values. There the position of one root determines
whether a second one is counted.

The spectral strategy comes from Grimmelt and Merikoski
\cite{GP,GK,GQ}. In particular their two quadratic forms
measuring returns on a finite quotient are central to our
proof. We give the estimates needed here with logarithmic
losses. We keep the polynomial fixed throughout, whereas
\cite{GQ} obtains uniformity in a varying constant term.
The signed application uses a truncated convolution identity.
The analytic issue in it is to go beyond the error obtained by
counting each residue class to within one integer.

\section{The estimates behind the sieve}\label{sec:estimates}

We use $s\sim S$ for $S<s\le2S$, $\rho(k)$ for the number of
roots modulo $k$, and $\tau$ for the divisor function. All
implicit constants may depend on $P$ and on fixed exponents of
divisor functions. We write $L=\log(2X)$ or $\log(2N)$ at the
scale under discussion. In estimates $L^{O(1)}$ denotes a
fixed power whose exponent may change.

\subsect{Two coefficients}
A root modulo $md$ gives roots on both factors. Put
\[
  a_{m,d}(n)=\alpha(m,n\bmod m)\beta(d,n\bmod d),
   \qquad |\alpha(m,r)|\le\tau(m)^h,\quad
          |\beta(d,t)|\le\tau(d)^h
\]
for a fixed $h\ge0$. The coefficients need only be defined
on roots. For an interval $\mathcal I$ let $|\mathcal I|_\Z$
be the number of integers in it.

\begin{thm}[Type II]\label{th:ii}
Suppose $1\le M,D\le X$, $MD\ge X$ and $T=MD^4/X^2\le1$.
Uniformly for $\mathcal I\subset[-C_0 X,C_0 X]$ an interval,
\begin{align}
 \Bigg|\sum_{m\sim M,d\sim D}
 \bigg(&\sum_{\substack{n\in\mathcal I\\md\mid P(n)}}a_{m,d}(n)
 -\frac{|\mathcal I|_\Z}{md}
 \sum_{\substack{n\bmod md\\md\mid P(n)}} a_{m,d}(n)\bigg)\Bigg|
 \notag\\
 &\hspace{35mm}\ll_{C_0} L^{O(1)}
                \left(\sqrt{MX}+XT^{1/8}\right).                 \label{eq:ii}
\end{align}
\end{thm}

For weights on the integers, the power range is that of
Grimmelt and Merikoski \cite[Theorem 1.5]{GQ} for
$an^2+h_0$ with $h_0>0$ squarefree and $(a,h_0)=1$.
Their result allows $h_0$ to vary and can give a better power
of $T$. Our estimate allows arbitrary powers of primes in both
supports, with separate labels on the roots, and is useful even
when $M/X$ and $T$ are small fixed negative powers of the
logarithm of sufficiently large exponent.

To see the issue with a common prime take $P(n)=n^2+1$ and
$m=d=5$. On the progression $n=2+5j$ the additional test is
\[
           5\mid 1+4j+5j^2,\qquad j\equiv1\pmod5.
\]
Thus the lift is $7\bmod25$ and the density on this
progression is $1/5$, while $\rho(5)/5=2/5$.
We centre the second test on each progression separately.
The two tests arising on squaring can then be read on a pair
of projective points.

\subsect{One coefficient}
Let $W(u,t)$ be smooth, supported for $1\le u\le2$ and
one-periodic in $t$, with $\int_0^1 W(u,t)\dd t=0$.
We use two kinds of weight $\Xi(k,n)$. The first is identically
one. The second vanishes for $(k,2A\Delta)>1$, and otherwise
is $\Psi_b(\ra(k,n))$, where $\Psi_b$ is a unitary character
on the invertible ideals of $\OO$ whose value on narrow
principal ideals is the frequency $b$ of the angle
in Section~\ref{sec:question}. More precisely, we use the
angle of the multiplier relative to the unit ideal. Such
extensions are described in Section~\ref{sec:ideals}.
For the first weight put $b=0$. Define
\begin{equation}\label{eq:wk}
     w(k)=\sum_{\substack{n\bmod k\\k\mid P(n)}}
                    \Xi(k,n)W(k/N,n/k).
\end{equation}

\begin{thm}[Type I at scale $N$]\label{th:i}
For $1\le D\le\sqrt N$ and $h\ge0$ fixed,
\begin{equation}\label{eq:i}
   \sum_{d\le D}\tau(d)^h\abs{\sum_{d\mid k}w(k)}
   \ll \norm{W}_{C^8}(1+|b|)^8 L^{O(1)}
            \sqrt N\,D(1+N/D^2)^{1/4}.
\end{equation}
\end{thm}

Here and below $C^j$ uses all partial derivatives of total
order at most $j$, including order zero. Taking both $M D$
and $X$ comparable to $N$ in Theorem~\ref{th:ii} gives
$T\asymp D^3/N$. Thus the two inputs reach $\sqrt N$ and
$N^{1/3}$ to within powers of $L$. For boundedly many cells the
cost of those margins is essentially the number of products
of two primes, each within a factor $L^{O(1)}$ of $\sqrt N$.
That cost accounts for the numerator $\log\log N$ in
\eqref{eq:prime}.

We first describe the matrices and prove the spectral
estimate for a smooth weight on them. Sections~\ref{sec:returns}
and \ref{sec:pairs} count returns of the projective points.
Sections~\ref{sec:labels}--\ref{sec:centre} prove
Theorems~\ref{th:ii} and \ref{th:i}. Section~\ref{sec:residues} retains the integer residue.
For a growing number of cells we allow the margins to grow
with the number of cells. Section~\ref{sec:partitions}
explains why this costs only a logarithm in the final bound. In the last two sections
we treat the related Type I question when the modulus can be
as large as the polynomial value. Two natural reference terms
then have to be distinguished.

\section{Bases attached to roots}\label{sec:forms}

Write $[a,b,c](x,y)=ax^2+bxy+cy^2$ and
$[v,z]_Q=Q(v+z)-Q(v)-Q(z)$. Use
\[
      G=\Ps(\R),\qquad \Gamma=\Ps(\Z).
\]
We write $(v,z)$ for a matrix with these columns, up to a
simultaneous sign. Its size $|\gamma|$ is the Frobenius norm
of either lift. Vector lengths are Euclidean.

Let $\qset$ be a list of representatives of the integral
forms of discriminant $\Delta$ under changes of basis of
determinant one, taking only positive forms in the definite
case. Include imprimitive forms and choose a positive first
coefficient in each class. Recall why the list is finite.
One can realise each form on an oriented unimodular lattice
for the fixed real form $[1,B,AC]$, by equality of the
signatures and discriminants. A reflection allows either
orientation. On every nonzero vector of this lattice the
absolute value of the form is at least one, since $\Delta$
is nonsquare. The shortest vector consequently has length
bounded below and, by Minkowski's theorem, bounded above.
Complete it to a basis and reduce the other vector along it.
Both lengths, hence the three integral coefficients, are
bounded.

\begin{lem}\label{lem:bases}
For $k\mid P(n)$ there is a unique $Q\in\qset$ and a
single orbit of bases $(v,z)\in\Gamma$ under its proper
automorphisms satisfying
\begin{equation}\label{eq:basis}
       Q(v)=k,\qquad [v,z]_Q=2An+B,\qquad Q(z)=A P(n)/k .
\end{equation}
Replacing $n$ by $n+kj$ replaces $z$ by $z+Ajv$.
One may take $|v|\ll\sqrt k$, and then
$|z|\ll(1+|n|)/\sqrt k$.
\end{lem}

\begin{proof}
The form with the three indicated coefficients has
discriminant $\Delta$, which proves the orbit assertion.
The action of the shear follows by substitution. For the
indefinite case write $Q$ as the product of two real
linear coordinates. Its proper automorphisms modulo sign
act by $(x,y)\mapsto(\eta^j x,\eta^{-j}y)$ with $\eta>1$.
Indeed a proper automorphism preserves the two null lines
separately. The group in these coordinates is discrete and
contains a nontrivial element by Pell's equation. Explicitly
for $Q=[a,b,c]$, $t^2-\Delta u^2=1$ gives the matrix with
rows $(t-bu,-2cu)$ and $(2au,t+bu)$. Balance the two
coordinates. In the definite case the bound on $v$ is
automatic. The equations $\det(v,z)=1$ and
$[v,z]_Q=2An+B$ have determinant of absolute value $2k$
as equations in $z$, which gives the last bound.
\end{proof}

For a smooth count choose a smooth even weight $\eta_Q(v)$,
homogeneous of degree zero on $Q(v)>0$, whose translates
under the proper automorphisms modulo sign sum to one.
In the definite case take the reciprocal of the group order.
Otherwise take a smooth partition by translates in
$\log|x/y|$, with compact support before translation.
In particular $|v|\ll\sqrt{Q(v)}$ on the support.
For real $g=(v,z)$ put
\[
        r=Q(v)>0,\qquad s=\frac{[v,z]_Q}{2Ar},\qquad
                  n_u=r(s+u)-\frac B{2A}.
\]
The determinant identity $[v,z]_Q^2-4Q(v)Q(z)=\Delta$ gives
\begin{equation}\label{eq:realchange}
              Q(z+Auv)=A P(n_u)/r .
\end{equation}
On integral bases put
\[
       E_Q(g)=\ind_{\{[v,z]_Q\equiv B\bmod 2A,\ A\mid Q(z)\}} .
\]
When $E_Q=1$, the numbers $n_j$ and $P(n_j)/r$ are integral
for all integers $j$. For any fixed root modulo $r$ the lifts
in \eqref{eq:basis} run through a translate of $\Z$ in the
$s$ coordinate. We weight them by a nonnegative smooth
compactly supported $\omega_0(s)$ with
$\sum_{j\in\Z}\omega_0(s+j)=1$. Together with $\eta_Q$,
this counts each root once.

\subsect{Finite actions}
Write $\Lp_l=\PP^1(\Z/l\Z)$ for the primitive columns modulo
multiplication by a unit, and use one point for $l=1$.
Two such columns define the same point precisely when their
determinant vanishes modulo $l$, by completion to a basis.
The action of $\Gamma$ is transitive. In fact reduction of
$\Sl(\Z)$ onto $\Sl(\Z/l\Z)$ is surjective by elementary
operations over each local ring and the Chinese remainder
theorem. The set
\[
        Y_l(Q)=\{[v]_l: Q(v)\equiv0\bmod l\}
\]
has size $\ll\tau(l)^{O(1)}$. On a prime power use the two
affine charts. A fixed quadratic of nonzero discriminant has
a bounded number of roots at powers of any prime. Away from
the leading coefficient and twice the discriminant this is
simple lifting. At a fixed bad prime, completing the square
reduces to square roots of a fixed nonzero integer, with
bounded multiplicity from the linear change. The same argument
gives $\rho(l)\ll\tau(l)^{O(1)}$.

\section{A kernel estimate with a logarithmic loss}\label{sec:kernel}

A smooth count on a finite quotient will require just two
shorter counts. For a vector $x$ on a finite set on which
$\Gamma$ acts by permutations, a return means an overlap
between $x$ and its translate. The two counts measure returns
of the input and of the output. We use the method of
\cite[Theorem 1.1]{GK} in the case of a balanced support.
We give details because the powers of logarithms in the
sieve require uniformity as the exceptional spectral parameter
approaches zero.

Let $\Gamma_q$ be the kernel of reduction modulo $q$ up to
a global sign, $\Gf_q=\Gamma/\Gamma_q$, and $\pi$ a
permutation representation of $\Gf_q$ with counting measure.
Inner products are linear in the first variable.
Write $\Pi$ for the average of $\pi$ on the finite group,
and for $Z\ge1$ put
\[
  \Rx_Z(x)=\sum_{\substack{\gamma\in\Gamma\\
                       |\gamma|^2\le C_1 Z^2}}
                \frac{|\langle\pi(\gamma)x,x\rangle|}{|\gamma|}.
\]
Here $C_1$ is a sufficiently large absolute constant.
In particular $\Rx_1(x)\ll\norm{x}^2$. For smooth $F$ on
$G$ let $\Sz(F)$ be the largest uniform norm of $F$ and
its invariant derivatives up to four on the left and four on
the right, including mixed derivatives, using a fixed basis.

\begin{prop}\label{prop:kernel}
Suppose $\supp F\subset\{g:|g|^2\le C_0 M\}$, $M\ge1$.
For any $Z_1,Z_2\ge1$,
\begin{align}
 &\abs{\sum_{\gamma\in\Gamma}F(\gamma)
              \langle\pi(\gamma)x,y\rangle
   -\frac{\int_G F(g)\dd g}{\vol(\Gamma\backslash G)}
                  \langle\Pi x,y\rangle} \notag\\
 &\quad\ll_{C_0}\Sz(F)\sqrt M\log(2M)
       \left(1+\frac M{Z_1 Z_2}\right)^{1/4}
                       \sqrt{\Rx_{Z_1}(x)\Rx_{Z_2}(y)} .
                                                       \label{eq:kernel}
\end{align}
\end{prop}

We use the standard unitary theory of $G$ \cite{Lang}.
The tempered part of a unitary representation is weakly
contained in the regular representation, so the norm there
of an integrated operator is bounded by the regular norm.
The other irreducibles apart from the trivial one are the
complementary series. In the right regular action on
$\Gamma_q\backslash G$ these occur discretely. Each contains
a rotation-invariant vector, giving an eigenfunction of
eigenvalue $1/4-\nu^2$ on the hyperbolic surface. Selberg's
$3/16$ theorem \cite{Sel} thus gives $0<\nu\le1/4$ at every
level here. We specify the complementary series model in the
next section.

\subsect{Point masses}
Embed the representation isometrically in copies of the left
regular representation of $\Gf_q$. On each orbit send a point
to the normalised indicator of the corresponding left coset
of its stabiliser. In a regular copy, send $\delta_h$ to the
point mass at $h^{-1}$ in $\Gamma_q\backslash G$. Denote this
last map by $J$. For $R(g)f(z)=f(zg)$ and
$R(F)=\int F(g)R(g)\dd g$, the kernel of $R(F)$ at output
$k^{-1}$ and input $h^{-1}$ is the sum of $F$ over
$k\Gamma_q h^{-1}$. Thus the first sum in \eqref{eq:kernel}
is the pairing of $R(F)Jx$ with $Jy$. The projection onto
constants gives exactly the second term. For several copies
one sums the matrix coefficients over the copies before
taking absolute values in a return.

Take the fields of the right action associated with
\[
 H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 K_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix}
\]
and $\Dop=1-H^2-S^2-K_0^2$. With the usual positive
self-adjoint realisation,
\begin{equation}\label{eq:point}
                  \norm{\Dop^{-1}Jx}_2\ll\norm{x}.
\end{equation}
Indeed, fixed small coordinate balls around the $h^{-1}$ are
disjoint and lift isometrically to translates of one ball in
$G$, by discreteness of $\Gamma$. On such balls the interior
elliptic estimate and the order two Sobolev embedding in
dimension three bound the squared value at the centre by a
constant times the local integral of
$|\Dop f|^2+|f|^2$. Sum and use $\Dop\ge1$, then dualise.
All these distributional pairings can equivalently be obtained
by approximating point masses by smooth functions in Sobolev
order $-2$ at each fixed level. For instance in a coordinate
ball the Fourier transforms of approximate identities converge
boundedly to one, and $(1+|\xi|^2)^{-2}$ is integrable
in three dimensions. The local norms of order two control the
cutoffs by the same elliptic estimate.

\subsect{Tempered spectrum}
By \eqref{eq:point} it suffices to bound the tempered norm of
$\Dop R(F)\Dop$. Integrating by parts gives a convolution
kernel bounded in modulus by $O(\Sz(F))$ times the indicator
of the original ball. In the regular representation we may
take this positive majorant before bounding the norm.
Writing $\mathcal K$ for the rotations, a bi-$\mathcal K$
invariant kernel acts through $G/\mathcal K=\HH$.
The identity $|g|^2=2\cosh d(i,gi)$ gives a ball of radius
at most $\log M+O_{C_0}(1)$ there. Its integral operator has
norm $\ll_{C_0}\sqrt M\log(2M)$ by Schur's test with the
function $(\operatorname{Im} z)^{1/2}$. Indeed the circle
average at radius $t$ is this function times
\[
     \frac1{2\pi}\int_0^{2\pi}
          (\cosh t-\sinh t\cos u)^{-1/2}\dd u
                  \ll (1+t)e^{-t/2}.
\]
Use the comparison of the denominator before exponentiation
with $e^{-t}+e^t\min(u,2\pi-u)^2$ and integrate with density
$\sinh t$. This gives the required bound even using only the
identity terms in the two return sums.

\section{Testing a mode against the spherical vector}\label{sec:modes}

We finish Proposition~\ref{prop:kernel}. The reason for using
a coefficient from mode zero to mode $m$ is a sign in a
binomial expansion. It allows a lower bound uniform for all
$0<\nu\le1/4$.

\subsect{A positive expansion}
Put $s=1/2+\nu$. In the circle model of the complementary
series the action is inverse change of variable times the
Jacobian of that change to the power $s$. The mode functions
$e^{imu}$, $m\in\Z$, are orthogonal with squared norms
\[
     c_m=\prod_{j=0}^{|m|-1}\frac{j+1-s}{j+s}
          \asymp (1+|m|)^{1-2s}.
\]
For the normalisation, the infinitesimal action of the
diagonal subgroup on the circle, up to an overall sign, is
$\sin u\,\partial_u+s\cos u$. Its coefficients from mode $m$
to $m+1$ and back are $(m+s)/2$ and $(s-m-1)/2$.
Skew adjointness gives the displayed ratio and we take
$c_0=1$. The comparison follows by taking logarithms,
uniformly for $1/2\le s\le3/4$. Write $e_m=c_m^{-1/2}e^{imu}$.

Let $a_t=\diag(e^{t/2},e^{-t/2})$. With a suitable origin on
the circle the image of $e_0$ under $a_t$ is
$(\cosh t-\sinh t\cos u)^{-s}$. Its coefficient against $e_m$
equals
\begin{equation}\label{eq:positive}
 \sqrt{c_m}\cosh(t/2)^{-2s}
     \sum_{j\ge0} b_j b_{j+|m|}r^{2j+|m|},
 \qquad r=\tanh(t/2),\quad b_j=\frac{s(s+1)\cdots(s+j-1)}{j!},
\end{equation}
where $b_0=1$. Expand the two factors with arguments
$r e^{iu}$ and $r e^{-iu}$. When $e^t\ge4(1+|m|)$,
keep $e^t\le j\le2e^t$. Each power of $r$ in this range is
bounded below by an absolute positive constant and
$b_j\asymp(1+j)^{s-1}$. Hence
\begin{equation}\label{eq:mode}
       |\langle\pi_s(a_t)e_0,e_m\rangle|
              \gg (1+|m|)^{-1/4} e^{(s-1)t}.
\end{equation}
The phase is constant as $t$ varies.

\subsect{The return bound}
Let $u_{V,m}(x)$ be the coefficient of $Jx$ in mode $m$ of
a complementary copy $V$. Include all copies in the following
sum. For $Z\ge1$ we claim
\begin{equation}\label{eq:spectralreturn}
       \sum_V Z^{2\nu_V}|u_{V,m}(x)|^2
                         \ll (1+|m|)^5\Rx_Z(x).
\end{equation}
For $Z<1+|m|$ this follows from \eqref{eq:point}.
Indeed $-H^2-S^2+K_0^2$ is central with eigenvalue $4s(1-s)$
on these parameters, as is seen on the constant circle mode, and $K_0$ has eigenvalue $\pm 2im$.
Thus $\Dop$ costs $O((1+|m|)^2)$, and
$Z^{2\nu_V}\le(1+|m|)^{1/2}$.

For $Z\ge1+|m|$ choose a nonnegative, nonzero smooth
$\psi$ supported in $(0,1)$. In Cartan coordinates
$k a_t k'$, $t>0$, take
\[
      F_m(k a_t k')=\overline{\chi_m(k)}
                              \psi(t-\log(4Z)),
\]
where $\pi_s(k)e_m=\chi_m(k)e_m$ and
$R(F_m)=\int_G F_m(g)R(g)\dd g$.
The right average selects $e_0$ and the left average
selects $e_m$. By \eqref{eq:mode} and the density
proportional to $\sinh t$, the multiplier between these
vectors has modulus $\gg(1+|m|)^{-1/4}Z^{1/2+\nu_V}$.
The adjoint sends mode $m$ back to mode zero in the same
copy. Orthogonality between the copies gives
\[
    \sum_V Z^{1+2\nu_V}|u_{V,m}(x)|^2
               \ll(1+|m|)^{1/2}\norm{R(F_m)^*Jx}_2^2.
\]

Unfold the square as in Section~\ref{sec:kernel}. Its kernel
on $G$ is bounded by the convolution of two ball indicators
of radius $\log Z+O(1)$ on $\HH$, times a fixed constant.
At distance $a$ the intersection of two such balls has area
$\ll Z e^{-a/2}$. Indeed the hyperbolic cosine of the distance
to the midpoint is at most the hyperbolic cosine of the
radius divided by $\cosh(a/2)$, by adding the two cosine
laws. The intersection is empty past twice the radius. At
$\gamma$ the bound becomes $O(Z/|\gamma|)$, with
$|\gamma|^2\ll Z^2$. The square is thus $\ll Z\Rx_Z(x)$,
proving \eqref{eq:spectralreturn}.

\subsect{Summing the modes}
By the triangle inequality in the circle integral, the
coefficient from $e_n$ to $e_m$ is bounded in modulus by
$\sqrt{c_m/c_n}$ times the spherical coefficient. The
calculation in Section~\ref{sec:kernel} with exponent $s$
bounds the latter by $O((1+t)e^{(s-1)t})$ uniformly,
using $e^{-t}+e^t u^2$ near zero. Integrate over the ball.
By four angular integrations by parts on each nonzero side,
the coefficient of $R(F)$ is bounded by
\[
 C\,\Sz(F)\sqrt M\,M^\nu\log(2M)
                (1+|m|)^{-4}(1+|n|)^{-4+1/4}.
\]
Insert $M^\nu\le(1+M/(Z_1 Z_2))^{1/4} Z_1^\nu Z_2^\nu$
and apply Cauchy over $V$, using \eqref{eq:spectralreturn}
twice. The sums over $m,n$ converge since
$4-1/4-5/2>1$. This proves \eqref{eq:kernel}. The same
proof allows the exponent $1/4$ on $1+M/(Z_1Z_2)$ to be
replaced by any admissible smaller upper bound for $\nu$.

\section{Returns to roots}\label{sec:returns}

We will sum the return counts over one or two moduli
$d,e\asymp D$. Here and below a fixed enlargement of a
dyadic interval is allowed. All powers of $\log(2D)$ are
written as $L_D^{O(1)}$. Fixed multiples of the moduli and
restriction to subsets cost only a change in the constants
in the positive upper bounds.

There are $O(S)$ matrices in $\Gamma$ with $|\gamma|^2\le S$.
For each primitive first column $v$ the second has
$O(1+\sqrt S/|v|)$ possibilities. Two useful consequences are
\begin{align}
  \Rx_Z(x)&\ll Z\norm{x}^2, \label{eq:basicR}\\
 \#\{|\gamma|^2\le S:\gamma z=z'\text{ in }\Lp_l\}
                  &\ll S/l\qquad (l\le S^{1/10}) .             \label{eq:pointpoint}
\end{align}
For the second, apply Proposition~\ref{prop:kernel} to point
masses, $Z_1=Z_2=1$ and a smooth majorant
$\psi(|g|^2/S)$, equal to one for $|g|^2\le S$, with
bounded invariant derivatives. Its integral is $O(S)$ and
the action is transitive on at least $l$ points. The error
$O(S^{3/4}\log(2S))$ is admissible.

\subsect{Small divisors}
For $1\le n\le T^{C_0}$, $T\ge2$ and $h$ fixed we use
\begin{equation}\label{eq:divisor}
 \tau(n)^h\ll_{h,C_0}
           \sum_{\substack{l\mid n\\l\le T^{1/10}}}\tau(l)^{C_h},
\end{equation}
where $C_h$ may depend on $C_0$. There are boundedly many
primes above $T^{1/10}$, with multiplicity. Group the others
by closing a group just before the product would exceed
$T^{1/10}$. Two successive groups have product above this
threshold, so their number is bounded too. Use
submultiplicativity and the group of largest divisor count.
We will repeatedly use
$\sum_{l\le T}\tau(l)^C/l\ll_C(\log(2T))^{O_C(1)}$, by the
Euler product.

\begin{lem}\label{lem:y}
For $y_d=\ind_{Y_d(Q)}$,
\begin{align}
 \sum_{d\asymp D}\tau(d)^h\Rx_D(y_d)&\ll D L_D^{O(1)}, \label{eq:y}\\
 \sum_{d,e\asymp D}\tau(de)^h
        \Rx_{D^2}(y_d\otimes y_e)&\ll D^2 L_D^{O(1)}.          \label{eq:yy}
\end{align}
The action on a pair is diagonal.
\end{lem}

\begin{proof}
A return at $d$ requires a common projective zero of $Q$
and $Q\circ\gamma$ modulo $d$. In particular $d$ divides
their homogeneous resultant. This follows locally from the
resultant identity in a chart with one unit coordinate.

For $|\gamma|^2\le S$, the resultant is $O_Q(S^{O(1)})$.
When it is nonzero let $N_\gamma$ be the least common
multiple of all moduli in the range with a common zero,
using one for an empty set. This integer divides the
resultant. Moreover every divisor $l$ of $N_\gamma$ has
a common zero, by reduction and the Chinese remainder
theorem. The latter fact is the reason for using this
particular divisor of the resultant.

For $l\le S^{1/10}$ the condition costs
$\ll\tau(l)^{O(1)}S/l$ matrices, by summing
\eqref{eq:pointpoint} over pairs in $Y_l(Q)$. Thus for
any fixed $h'$ we have
\[
  \sum_{\substack{|\gamma|^2\le S\\
                   \operatorname{Res}(Q,Q\circ\gamma)\ne0}}
              \tau(N_\gamma)^{h'}\ll S(\log(2S))^{O(1)}
\]
by \eqref{eq:divisor}, increasing the exponent in the
polynomial size bound if necessary. This covers all choices
of one or two moduli, their weights and all returning points.

If the resultant vanishes, irreducibility over $\Q$ and
invariance of discriminant give $Q\circ\gamma=\pm Q$.
There are $O_Q(\log(2S))$ such matrices by the description
of the stabiliser in Lemma~\ref{lem:bases}, since the negative
sign gives at most one more coset. Sum the divisor bounds
over all moduli in this case. With $i=1,2$ moduli the total
up to $S\ll D^{2i}$ is $\ll (S+D^i)L_D^{O(1)}$.
Multiply by $S^{-1/2}$ and sum dyadically.
\end{proof}

We will also use
\begin{equation}\label{eq:infty}
      \sum_{d\asymp D}\tau(d)^h\Rx_D(\delta_{\infty_d})
                 \ll D L_D^{O(1)},\qquad \infty_d=[(1,0)^t]_d .
\end{equation}
Indeed $d\mid\gamma_{21}$. For nonzero lower left entry,
\eqref{eq:divisor} and \eqref{eq:pointpoint} give
$O(S L_D^{O(1)})$ up to $S\ll D^2$. The $O(\sqrt S)$
translations allow all $d$, giving
$O(D\sqrt S L_D^{O(1)})$. Sum as before.

\section{Returns to one or two lists of indices}\label{sec:pairs}

For an interval $\mathcal J$ of $H$ integers with $|j|\ll D$
put $v_j=(Aj,1)^t$ and
\[
           x_d=\sum_{j\in\mathcal J}\delta_{[v_j]_{Ad}} .
\]
Thus $1\le H\ll D$. The same notation will be used with
coefficients of modulus at most one on the point masses.

\begin{lem}\label{lem:x}
With $Z=1+D/H$,
\begin{align}
  \sum_{d\asymp D}\tau(d)^h\Rx_Z(x_d)
                     &\ll D H L_D^{O(1)},                  \label{eq:x}\\
  \sum_{d,e\asymp D}\tau(de)^h\Rx_{Z^2}(x_d\otimes x_e)
                     &\ll D^2 H^2 L_D^{O(1)} .              \label{eq:xx}
\end{align}
These estimates and Lemma~\ref{lem:y} allow any fixed
enlargement of the radius in the return count.
\end{lem}

\begin{proof}
For $|\gamma|^2\le S\ll Z^4$ the two return conditions imply
\[
   d\mid F_\gamma(j,j'),\qquad e\mid F_\gamma(k,k'),
   \qquad F_\gamma(j,j')=\det(\gamma v_j,v_{j'}).
\]
We need just the first in the single count. All determinants
are $O(D^4)$.

\subsect{Nonzero determinants}
Use a prime on a summation sign to omit zero determinants.
If $S\ge D^{1/4}$, then for any fixed $a\ge0$,
\[
   \sideset{}{'}\sum_{|\gamma|^2\le S}
           \tau(|F_\gamma(j,j')|)^a\ll S L_D^{O(1)}.
\]
Indeed use \eqref{eq:divisor} at $T=S$ and apply
\eqref{eq:pointpoint} to $[v_j]_l,[v_{j'}]_l$.
If $H\ge D^{1/4}$ we have instead, for every $\gamma$,
\[
   \sideset{}{'}\sum_{j,j'\in\mathcal J}
        \tau(|F_\gamma(j,j')|)^a\ll H^2 L_D^{O(1)} .
\]
For $l\le H^{1/10}$ and fixed $j$, the image point either has
no representative of second coordinate one or determines
$Aj'$ modulo $l$, allowing at most $A(1+H/l)$ choices.
This proves the claim by \eqref{eq:divisor} at $T=H$.

With $i=1,2$ nonzero determinants the total through $S$
is consequently $\ll S H^{2i} L_D^{O(1)}$, using Cauchy
for the two moments. When both $S,H<D^{1/4}$, the bound
$O_\eps(D^\eps S H^{2i})$ already suffices since this is
$O(D^i H^i\sqrt S)$ for $\eps=1/10$.

\subsect{One vanishing determinant}
The relation is $\gamma v_j=\pm v_{j'}$ by primitivity.
For fixed $j,j'$ and one sign the matrices form a progression
of step of norm $|v_j||v_{j'}|$. To see this, complete the
two columns to integral bases and vary the shear. The step
is the outer product of $v_{j'}$ and a primitive row normal
to $v_j$. The number of choices of $\gamma,j,j'$ is thus
$O(H^2+\sqrt S L_D^2)$. With lower row $(c,d_0)$ and
$c\ne0$, one has $cAj+d_0=\pm1$ so at most two choices
per matrix, giving also $O(S)$. The minimum is
$O(H\sqrt S L_D^2)$. The translations have the same bound
since there are $O(\sqrt S)$ of them.

For the single count sum $d$ freely at cost $D L_D^{O(1)}$.
For the double count with the other determinant nonzero
apply the moment over $k,k'$ when $H\ge D^{1/4}$. The
total $\ll D H^3\sqrt S L_D^{O(1)}$ is admissible. Otherwise
$O_\eps(D^{1+\eps}H^3\sqrt S)$ suffices.

\subsect{Two vanishing determinants}
If $j=k$, then $j'=k'$ and the preceding single count
of indices and matrices applies. For $j\ne k$ and $c\ne0$,
the two equations on the lower row give $|cA(j-k)|=2$.
For each $j,k$ there are boundedly many lower rows, then
$O(\sqrt S)$ upper rows and the image indices are determined.
Translations also give $O(H^2\sqrt S)$ choices. Sum both
moduli freely, with their divisor weights.

Together the estimates for $i$ points are bounded by
\[
            (S H^{2i}+D^i H^i\sqrt S)L_D^{O(1)} .
\]
Weight by $S^{-1/2}$ and sum dyadically to $O(Z^{2i})$.
Since $Z H\ll D$, this gives both assertions.
\end{proof}

\section{Reading the second root on a single point}\label{sec:labels}

We now prove Theorem~\ref{th:ii}. Choose $0\le r<m$ with
$m\mid P(r)$ and use Lemma~\ref{lem:bases} with $k=m,n=r$.
The resulting matrix $\gamma=(v,z)$ has $|\gamma|^2\ll M$,
and $Q,\gamma$ recover $m,r$. The condition at $r+mj$ is
\begin{equation}\label{eq:secondpoint}
       md\mid P(r+mj)\quad\Longleftrightarrow\quad
                      [\gamma v_j]_{Ad}\in Y_{Ad}(Q),
\end{equation}
by \eqref{eq:realchange}. The following observation gives the
label for $\beta$ without specifying another column.

\begin{lem}\label{lem:read}
For $Q=[a,b,c]$, $w$ a primitive column modulo $Ad$
with $Ad\mid Q(w)$, the residue
\[
           b_Q([w])=[v,w]_Q\bmod 2Ad
\]
is determined by $[w]_{Ad}$, where $(v,w)$ is a unimodular
integral lift. If $b_Q([w])\equiv B\bmod 2A$ then
$(b_Q([w])-B)/(2A)$ is a root of $P$ modulo $d$.
\end{lem}

\begin{proof}
Use $\det(v,w)=1$ to write
\[
       [v,w]_Q=b+2(a v_1w_1+b v_2w_1+c v_2w_2).
\]
The expression in parentheses is computed modulo $Ad$.
Under $w\mapsto u w$, $v\mapsto u^{-1}v+t w$ it changes
by $tu Q(w)$, which vanishes there. These are all the
choices. The root assertion follows from
$[v,w]_Q^2-\Delta=4Q(v)Q(w)$ and
$(2An+B)^2-\Delta=4A P(n)$.
\end{proof}

Define $b_d(\gamma,j)$ to be zero off the condition on the
right of \eqref{eq:secondpoint}, and also zero if the
congruence modulo $2A$ in Lemma~\ref{lem:read} fails.
Otherwise use the value of $\beta$ at the root just
constructed. On an original matrix, the label is $r+mj$
modulo $d$, since $w=z+Ajv$ and
$[v,w]_Q=2A(r+mj)+B$.

On every matrix $b_d$ is periodic in $j$ of period $d$,
with at most $\tau(d)^{O(1)}$ nonzero terms per period up to
a constant. Indeed $[v_j]_{Ad}$ are distinct for $j\bmod d$.
Put
\[
       c_d(\gamma)=\frac1d\sum_{t\bmod d} b_d(\gamma,t),
       \qquad U_d(\gamma,j)=b_d(\gamma,j)-c_d(\gamma).
\]
For each $m$ the original matrices satisfy the exact identity
\begin{equation}\label{eq:liftaverage}
   \sum_{\substack{r\bmod m\\m\mid P(r)}}\alpha(m,r)c_d(\gamma)
          =\frac1d\sum_{\substack{n\bmod md\\md\mid P(n)}}a_{m,d}(n).
\end{equation}
This is the bijection $n=r+mt$ for $t\bmod d$.
It includes the example $5,25$ from Section~\ref{sec:estimates}.

The number of indices $j$ with $r+mj\in\mathcal I$ differs
from $|\mathcal I|_\Z/m$ by at most one. Since
$|c_d|\ll \tau(d)^{O(1)}/d$, the total cost of rounding in
\eqref{eq:liftaverage} is $\ll M L^{O(1)}$.
It remains to bound
\begin{equation}\label{eq:remaining}
  \sum_{m\sim M}\sum_{\substack{0\le r<m\\m\mid P(r)}}\alpha(m,r)
         \sum_{d\sim D}\sum_{r+mj\in\mathcal I} U_d(\gamma,j).
\end{equation}
The test $U_d$ is now defined on a larger set of matrices
than those giving the sum. This freedom will be used after
Cauchy's inequality.

\section{The variance after enlargement}\label{sec:variance}

Write $J_0=X/M\le D$. For a fixed interval $\mathcal J$
of $H\ge1$ indices with $|j|\ll_{C_0} J_0$ consider
\[
        \sum_{m\sim M}\sum_r \abs{\sum_{d\sim D}
                           \sum_{j\in\mathcal J}U_d(\gamma,j)}^2 .
\]
Here and below $r$ runs over the roots in \eqref{eq:remaining}.
Enlarge this positive sum to the list of $Q$ and all
$\gamma\in\Gamma$, with a nonnegative smooth weight
$F(\gamma)=\psi(|\gamma|^2/M)$ equal to one on the original
range and zero for $|\gamma|^2>C_1' M$. This introduces no
multiplicities on the original data. We claim the bound
\begin{equation}\label{eq:variance}
       \ll L^{O(1)}
       \left(MH+\sqrt M D^2 H(1+M H^2/D^4)^{1/4}\right).
\end{equation}

\subsect{Finite average}
Expand in $d,e$ and take the uniform average modulo
$A[d,e]$, where $[d,e]$ denotes the least common multiple.
Right multiplication by a shear of step $At$ preserves the
average and shifts every $j$ by $t$. The centres are unchanged.
Thus at each matrix we may first average over $t\bmod[d,e]$.
Conditional on $t\bmod g$, $g=(d,e)$, the lifts to the two
moduli are independent. This follows from the Chinese
remainder theorem with the compatibility condition.

For one residue $u\bmod d$ of the periodic test, its
centred indicator summed over $\mathcal J$ has conditional
expectation
\[
        \frac gd\left(\#\{j\in\mathcal J:j+t\equiv u\bmod g\}
                      -H/g\right).
\]
Its modulus is at most $g/d$ and its mean absolute value
at most $2H/d$. Multiply the latter bound by $g/e$ on the
other side, allowing for the number of residues and the
weights. The absolute covariance is
$\ll\tau(de)^{O(1)} H g/(de)$. Summing gives
$O(H L^{O(1)})$ by using $g\le\sum_{l\mid d,e}l$.
The volume factor in Proposition~\ref{prop:kernel} is $O(M)$.

\subsect{Two uncentred tests}
In the term with $b_d$ and $\overline{b_e}$ take the input
$x_d\otimes x_e$ of Lemma~\ref{lem:x}. The output has modulus
bounded by $\tau(de)^{O(1)} y_{Ad}\otimes y_{Ae}$, by
Lemma~\ref{lem:read}. We can use this majorant in absolute
return counts. Set
\[
                Z_1=(1+D/H)^2,\qquad Z_2=D^2 .
\]
Apply \eqref{eq:kernel} and Cauchy over $d,e$. By
\eqref{eq:xx} and \eqref{eq:yy} the total discrepancy is
\[
        \ll L^{O(1)}\sqrt M D^2 H(1+M H^2/D^4)^{1/4}.
\]

\subsect{At least one centre}
For a centre replace $x_d$ in the input by
\[
             \frac Hd\sum_{t\bmod d}\delta_{[v_t]_{Ad}} .
\]
Its norm is $H/\sqrt d$, whereas $\norm{x_d}\ll\sqrt H$
since $H\ll D$. The tensor product with at least one such
replacement has norm $\ll H^{3/2}/\sqrt D$. Keep $Z_2=D^2$
but use $Z_1=1$. The sum of discrepancies is
\[
   \ll L^{O(1)} \sqrt M\,D^{3/2} H^{3/2}
                          (1+M/D^2)^{1/4}.
\]
It is absorbed in \eqref{eq:variance}, since
$(H/D)^2(1+M/D^2)\ll1+M H^2/D^4$.
This is where the exponent $1/4$ on the spectral loss
suffices without any extra margin.

\subsect{Moving intervals}
The index intervals in \eqref{eq:remaining} lie in a fixed
interval of length $O_{C_0}(J_0)$. Split each into $O(L)$
dyadic blocks from a fixed grid and use Cauchy, bounding the
sum of squares by the one over all grid blocks. At a given
scale the sum of the lengths is $O_{C_0}(J_0)$. By
\eqref{eq:variance} the resulting second moment is
\begin{align*}
 &\ll L^{O(1)}
       \left(MJ_0+\sqrt M D^2 J_0(1+1/T)^{1/4}\right)\\
 &\ll L^{O(1)}\left(X+ M J_0^2 T^{1/4}\right),
\end{align*}
since $T=D^4/(MJ_0^2)\le1$. Cauchy's inequality in $m,r$
now costs $\sqrt M L^{O(1)}$ outside the square root.
This proves Theorem~\ref{th:ii}.

Two refinements will be useful. First, if the bound on
$\nu$ in Section~\ref{sec:kernel} is $\theta\le1/4$, one
may replace $1/8$ in \eqref{eq:ii} by $1/4-\theta/2$.
Indeed the comparison for the terms with a centre still
holds, since $(H/D)^{1/2-2\theta}\ll1$, and the second moment
then contains $T^{1/2-\theta}$.

\begin{cor}\label{cor:residue}
Restrict to $(md,q)=1$, impose $n\equiv t\bmod q$ in the
interval sum of \eqref{eq:ii}, and divide its reference
term by $q$. The bound holds with an extra factor $\sqrt q$.
\end{cor}

\begin{proof}
For each $m,r$ one residue of $j\bmod q$ is permitted.
The new rounding cost follows from a count of
$|\mathcal I|_\Z/(mq)+O(1)$. Partition the second moment
in $m,r$ by the permitted residue before enlarging each
positive sum. For each of these at most $q$ sums keep only
the specified residue in every grid interval. In the finite
average the active indices now form a progression of step
$q$, invertible modulo $(d,e)$. Its count in each residue
modulo $(d,e)$ is still within one of the mean.
In the return bounds for the input we have only removed
terms from nonnegative lists. In a centre use the new,
smaller number of indices in place of $H$.
This costs at most $q$ in the second moment, as asserted.
\end{proof}

\section{The root and the first column}\label{sec:centre}

We prove Theorem~\ref{th:i}. In contrast with the variance,
we will count the original bases with their actual weights.
The angle is read on the first column, and the zero integral
of $W$ will be used on the second.

Suppose first that the weight involves ideals. A form
representing $k$ coprime to $\Delta$ is primitive. For
$Q=[a,b_0,c]$ in the list put
\[
  \rb_Q=\Z a+\Z\frac{b_0-\sqrt\Delta}{2},\qquad
  \alpha(v)=a v_1+\frac{b_0-\sqrt\Delta}{2}v_2 .
\]
This is an ideal of norm $a$ since the second basis element
generates the order and satisfies a monic quadratic with
constant term $ac$. Moreover
$\rb_Q\overline{\rb_Q}=a\OO$ by $(a,b_0,c)=1$.
One has $\N\alpha(v)=aQ(v)$. For the bases in
\eqref{eq:basis}, taking the trace and the difference of the
two conjugates gives
\begin{equation}\label{eq:column}
   \frac{\alpha(z)}{\alpha(v)}
                  =\frac{2An+B-\sqrt\Delta}{2k},\qquad
             \ra(k,n)=\frac k{\alpha(v)}\rb_Q .
\end{equation}
The sign of the square root follows from $\det(v,z)=1$.
In the real case the multiplier has positive norm and we
can change the overall sign to make it totally positive.
In either case its angle is the angle of
$\overline{\alpha(v)}$, since $k/\alpha(v)=\overline{\alpha(v)}/a$.
The character on the right of \eqref{eq:column} is a constant
of modulus one times a smooth even function $V_Q(v)$ of
the direction. On $Q(v)\asymp N$ and the support of $\eta_Q$
its derivatives of order $j$ in $v/\sqrt N$ are
$O_j((1+|b|)^j)$. Absorb the constant in $V_Q$.
For the weight one set $V_Q=1$, retaining imprimitive forms.

For the sum on multiples of $d$ take the real weight
\begin{equation}\label{eq:directweight}
    \eta_Q(v)\omega_0(s)V_Q(v)
            W\left(\frac{Q(v)}N,s-\frac{B}{2A Q(v)}\right).
\end{equation}
Here $s$ is as in Section~\ref{sec:forms}. The weight is
zero outside $Q(v)>0$. The finite conditions are $E_Q=1$,
$d\mid Q(v)$ and, in the ideal case, $(Q(v),2A\Delta)=1$.
The partitions in Section~\ref{sec:forms} give exactly
$\sum_{d\mid k}w(k)$ after summing over $Q$ and the bases.
On the support $|v|,|z|\ll\sqrt N$ by the two linear equations
for $z$. In the normalised coordinates $v/\sqrt N,z/\sqrt N$,
the invariant derivatives are fields with linear coefficients.
Thus $\Sz$ of \eqref{eq:directweight} is
$\ll\norm{W}_{C^8}(1+|b|)^8$.

At fixed first column the Haar measure on the second is
proportional to $\dd s$, by invariance under real shears.
The integral in $s$ vanishes because
$\sum_{j\in\Z}\omega_0(s+j)=1$ and the second variable of
$W$ has mean zero. So there is no constant contribution.

The condition $d\mid Q(v)$ uses point $\infty_d$ in the input
of Proposition~\ref{prop:kernel} and $y_d$ in the output.
The remaining congruences are modulo a fixed integer. To
insert them take a tensor product with the regular action
modulo that integer, using the point mass at the identity
and the indicator of the permitted set. This changes absolute
return bounds by at most a fixed factor. For $d\asymp D_0$
take $Z_1=Z_2=D_0$. By \eqref{eq:infty}, \eqref{eq:y} and
Cauchy over $d$ the discrepancy is bounded by the right
side of \eqref{eq:i} with $D_0$ in place of $D$.
Summing dyadically proves the theorem.

\section{Keeping the integer residue}\label{sec:residues}

For an integer $q\ge1$ fix a unit $c\bmod q$ and any
$t\bmod q$. As with the point modulo one, we require the
frequency zero of the new test to vanish. Take smooth $F$
supported in $[1,2]$ and $G_0$ supported in $(0,1)$, and
write $\overline G_0=\int_0^1 G_0(u)\dd u$. Use the actual
representative of each root in
\begin{align}
  w_{c,t}(k)={}&\ind_{\{k\equiv c\bmod q\}}F(k/N)
   \sum_{\substack{0\le n<k\\k\mid P(n)}}\Xi(k,n)
   \left(\ind_{\{n\equiv t\bmod q\}}G_0(n/k)
                         -\frac{\overline G_0}q\right).
                                                        \label{eq:residue}
\end{align}
As before $\Xi$ is one or the ideal weight of
Section~\ref{sec:estimates}.

\begin{lem}\label{lem:resi}
The estimate \eqref{eq:i} holds for \eqref{eq:residue} with
$\norm{W}_{C^8}$ replaced by
$q^{3/2}\norm{F}_{C^8}\norm{G_0}_{C^8}$.
\end{lem}

\begin{proof}
For the first term in \eqref{eq:residue}, in the count by
bases of Section~\ref{sec:centre} use the real factor
$G_0(s-B/(2Ak))$ without $\omega_0(s)$. Its support already
selects the lift $0<n<k$. The finite condition is
\[
           [v,z]_Q\equiv B+2At\bmod 2Aq.
\]
For the second term select all lifts with weights
$\omega_0(s)$ as before. Both terms have the common condition
$Q(v)\equiv c\bmod q$.

In the finite average for each term, the shear of step
$Aj$ fixes the common conditions and replaces the integer
root by $n+kj$ modulo $q$. Since $k$ is a unit, the first
term has finite density $1/q$ times that for the second
term before scalar weights. In the real integral at fixed
$v$, the two functions of $s$ have integrals $\overline G_0$
and one. Thus the two constant terms agree after inserting
$\overline G_0/q$. For the discrepancies, inserting the finite
conditions uses the regular representation at modulus
$2A|\Delta|q$. Its order is $O_P(q^3)$, so only the norm of
the output indicator introduces a factor $O_P(q^{3/2})$.
Indeed in absolute return counts the output is bounded
pointwise by $y_d$ tensored with the constant one vector of
the regular action. The input in that action is a point
mass. Apply the proof of \eqref{eq:i}.
\end{proof}

The separate uses of residue conditions are important here.
On a progression in Theorem~\ref{th:ii} one knows which
indices are allowed. For the single divisor in
Lemma~\ref{lem:resi}, the proportion $1/q$ comes from the
finite average, whereas the integral comes from the real
shear. There is no need to invert $A$ modulo $q$, even when
$q$ shares primes with $2A\Delta$. Neither step requires the counting interval to cover
a whole period of the other variable.

\section{Where to stop the sieve}\label{sec:sieve}

For a sequence $w$ supported on $N<k\le2N$ put $L=\log(2N)$,
and take a parameter $\Bstar\ge L$. The usual logarithmic
version takes $\Bstar=L$. For the partitions of
Theorem~\ref{th:cells} we take $\Bstar=YL$. Consider the estimates
\begin{align}
 &\sum_{d\le N^{1/2}\Bstar^{-B_0}}\tau(d)^h
       \abs{\sum_{d\mid k}w(k)}\ll N\Bstar^{-A_0},                \label{eq:sI}\\
 &\abs{\sum_{\Bstar^{B_0}\le d\le N^{1/3}\Bstar^{-B_0}}
           \sum_m \alpha_m\beta_d w(md)}\ll N\Bstar^{-A_0}.
                                                               \label{eq:sII}
\end{align}
In \eqref{eq:sII} take $|\alpha_m|\le\tau(m)^h$,
$|\beta_d|\le\tau(d)^h$. We require the estimates for
each fixed $h,A_0>0$ with some $B_0$ depending on them,
provided $\Bstar\le N^\delta$ for some sufficiently small fixed
$\delta=\delta(h,A_0)>0$. We can always increase $B_0$ and
then decrease $\delta$. Constants may depend on the fixed
parameters of the sequence.

\begin{lem}\label{lem:inputs}
The sequences \eqref{eq:wk} and \eqref{eq:residue} satisfy
\eqref{eq:sI} and \eqref{eq:sII} uniformly when $q,1+|b|$
and the $C^8$ norms of the tests are at most $\Bstar^u$
for fixed $u$.
\end{lem}

\begin{proof}
The first estimate follows from Theorem~\ref{th:i} and
Lemma~\ref{lem:resi}. For the second, $\Xi=1$ already factors. For ideal weights
we have on the allowed moduli
\begin{equation}\label{eq:split}
          \ra(md,n)=\ra(m,n)\ra(d,n) \qquad(md\mid P(n)).
\end{equation}
At each prime the root selects one of the two split primes,
and the valuations add even when $(m,d)>1$. This can be seen
directly by localising the evaluation maps at the two simple
roots. Thus $\Xi$ is the product of two root labels, including
the coprimality indicators.

Split $m,d$ into dyadic ranges $M,D$ and apply
Theorem~\ref{th:ii} with $X=N/8$. On a contributing pair
$MD>N/4$, $M\ll N/D$ and $T\ll D^3/N$. Insert
\[
           \omega_0(n/(md)) W(md/N,n/(md))
\]
in the sum on integers. This gives exactly one period of the
test. The bounds for all mixed derivatives, with
at most one derivative in each of $m/M,d/D,n/N$, cost a fixed
power of $\Bstar$. Partial summation in the three variables is
therefore admissible. In the reference term the sum of this
test over integral $n$ divided by $md$ is $O(\Bstar^u/N)$, by the
zero integral and a Riemann sum estimate. Its total contribution
is $\Bstar^{O(1)}$ using the bounds on $\rho$ and all the weights.

For \eqref{eq:residue} split $md\equiv c\bmod q$ into
at most $q$ pairs of unit classes. The first term uses
$F(md/N)G_0(n/(md))$ with Corollary~\ref{cor:residue},
which supplies the factor $1/q$ in its reference. For
the other term use
$F(md/N)\omega_0(n/(md))\overline G_0/q$
in Theorem~\ref{th:ii}. The continuous reference terms
cancel. The quadrature error and the losses from the
classes, the corollary and partial summation are bounded by
fixed powers of $\Bstar$.

The two savings from \eqref{eq:ii} are $D^{-1/2}$ and
$(D^3/N)^{1/8}$. Increase $B_0$ to absorb all fixed powers of $\Bstar$,
then take $\delta$ small enough to absorb the quadrature
error.
\end{proof}

We give the sieve step explicitly. Set $\ell=\log\Bstar$.
In the next two results we always shrink $\delta$ after
fixing $B_1$ so that $\delta B_1<1/100$ and the inputs
hold at all the finitely many precisions used. Write $P^-,P^+$ for least
and greatest prime factor, with $P^-(1)=\infty$ and
$P^+(1)=1$.

\begin{lem}\label{lem:sieve}
Assume \eqref{eq:sI} and \eqref{eq:sII}. For fixed $h,A_0$
choose $B_1$ sufficiently large and let
\[
        y=\Bstar^{B_1},\qquad z=N^{1/3}\Bstar^{-2B_1},\qquad
                  U=N^{1/2}\Bstar^{-3B_1}.
\]
For $|\gamma_u|\le\tau(u)^h$ and bounded constants $c_1,c_2$,
\begin{equation}\label{eq:rough}
 \sum_{u<y}\gamma_u\sum_{P^-(v)>z}w(uv)
          \left(c_1+c_2\sum_{\substack{z<p\le U\\p\mid v}}1\right)
                    \ll N\Bstar^{-A_0}.
\end{equation}
\end{lem}

\begin{proof}
Expand the exclusion of primes up to $z$ by inclusion and
exclusion. For products $d<y$ the sum runs over multiples
of $ud$ or $udp$, since $p>z$ is prime to $d$. These moduli
are at most $y^2 U=N^{1/2}\Bstar^{-B_1}$, and their coefficients
are bounded by a fixed power of the divisor function after
grouping equal products. Apply \eqref{eq:sI}.

For each remaining squarefree product take the primes in
decreasing order. Stop at the first product $d$ reaching $y$.
Then
\[
       y\le d\le yz,\qquad d/P^-(d)<y,\qquad P^+(d)\le z .
\]
The remaining available primes are exactly those strictly
below $P^-(d)$. Summing their signs gives the factor
$\mu(d)\ind_{\{P^-(v/d)\ge P^-(d)\}}$ including the sign
of $d$. Put $m=uv/d$, so that $u\mid m$. The prime sum in
parentheses uses $m/u$ in place of $v$.

Separate $P^-(m/u)\ge P^-(d)$ at cost $O(L)$ in the sum of
absolute coefficients. For this, code infinity by $2N+2$
rounded up and expand the indicator of the nonnegative
differences on a cyclic group of order between $8N+16$ and
$9N+24$. The geometric progression gives the claimed cost.
At each frequency sum over $u\mid m$ first. The resulting
weight on $m$ is divisor bounded, and $yz=N^{1/3}\Bstar^{-B_1}$.
Apply \eqref{eq:sII} with two spare logarithms. The choices
of exponents of divisor functions here depend on $h$ alone,
so $B_1$ may be taken last.
\end{proof}

\begin{cor}\label{cor:sieve}
If in addition $|w(k)|\ll1$ on products of at most three primes,
with multiplicity, then, for $\Bstar\le N^\delta$ as above,
\[
                        \sum_p w(p)\ll N\ell/L^2 .
\]
\end{cor}

\begin{proof}
Take $u=1$, $c_1=1$, $c_2=-1$ in \eqref{eq:rough}.
The surviving $v$ have at most three prime factors.
A prime has weight one. For $v=pq$, $p\le q$, we have
$q>U$, and the weight vanishes unless $p>U$.
The number of exceptions is
\[
       \ll \frac NL\sum_{U<p\le\sqrt{2N}}\frac1p
                    \ll N\ell/L^2
\]
by Chebyshev's bound on each dyadic interval.
For three primes all lie in $(z,2N/z^2]$. Applying the
same estimate twice gives $O(N\ell^2/L^3)$ triples.
This proves the claim.
\end{proof}

\section{Directions in an order}\label{sec:ideals}

We record the character and prime ideal facts needed to
pass from \eqref{eq:wk} to arcs. Let $K_\Delta=\Q(\sqrt\Delta)$.
Write $\mathcal A$ for the group of invertible fractional
$\OO$-ideals and $\mathcal P^+$ for its narrow principal
subgroup. Its index is $h^+$. Recall that the conductor
is $f\mathcal O_{K_\Delta}$ with $\OO=\Z+f\mathcal O_{K_\Delta}$.
Extension and contraction identify ideals prime to $f$ in the
two orders. Indeed the localisations agree away from $f$,
and at its primes one prescribes the unit ideal. Every narrow
class contains a representative prime to $f$, by choosing a
totally positive multiplier approximating inverse local
generators there. This uses weak approximation, and denominators
away from $f$ can be cleared by a positive integer prime to $f$.
The resulting class group is a quotient of the narrow ray
class group modulo $f$ in the field. A totally positive element
congruent to one at the conductor generates the unit ideal
locally there in both orders. These facts also give finiteness
of $h^+$.

Write $e(t)=\exp(2\pi i t)$. On $\mathcal P^+$ the function
$e(b\vartheta(\xi\OO))$, relative to the unit ideal,
is a well-defined character for each integer $b$. Extend to a
character $\Psi_b$ of $\mathcal A$ by choosing roots on lifts
of cyclic generators of $\mathcal A/\mathcal P^+$.
All extensions differ by characters of this finite quotient.
In particular, on restriction to a class with representative
$\rb$ one has
\[
           e(b\vartheta(\ra))=\Psi_b(\ra)/\Psi_b(\rb).
\]
The class restriction can be expanded by finite Fourier
inversion.

\begin{lem}\label{lem:primeideal}
For fixed $u,A_0>0$ and $|b|\le L^u$ we have
\begin{equation}\label{eq:primeideal}
  \sum_{\substack{N<p\le t\\ n\bmod p,\ p\mid P(n)}}
             \Psi_b(\ra(p,n))
   =\ind_{\{\Psi_b=1\}}\int_N^t\frac{\dd v}{\log v}
            +O_{P,u,A_0}(N L^{-A_0})\qquad (N\le t\le2N).
\end{equation}
\end{lem}

\begin{proof}
For large $N$ the primes in question are away from $2A\Delta$.
The degree one prime ideals above them correspond bijectively
to the roots by \eqref{eq:rootideal}, since $A$ is invertible.
The lifted character on ideals of the maximal order prime
to $f$ is a Hecke character of bounded finite conductor.
On a totally positive generator congruent to one at the
conductor its value is the stated archimedean character.
Its archimedean parameters are $O_P(1+|b|)$. For $b\ne0$
its square is nontrivial on the direction variable, even
after any twist by an imaginary power of the norm. This
also follows by weak approximation at the infinite places
and the conductor. For $b=0$ the family is finite and only
the trivial class character can lift to the trivial character.

Here we use the classical zero-free region for Hecke
$L$-functions and the prime ideal theorem derived from it
\cite{Coleman,IK,Neu}. We give the uniformity details.
For a nonzero frequency the region required up to height
$T\ge2$ is
\[
         \sigma\ge1-c_P/\log(3+T+|b|).
\]
There is no exceptional real-character case by the preceding
observation. At frequency zero one may decrease $c_P$ for
the finitely many fixed characters. In the truncated explicit
formula for the logarithmic derivative, take height of order
$\exp(\sqrt{\log N})$. The sum of $1/(1+|\operatorname{Im}\rho|)$
over zeros up to this height is
$O_P(\log^2(3+T+|b|))$ by the local zero count. The region
and the functional equation also give
$1/|\rho|\ll_P\log(3+T+|b|)$ at heights at most one for
nontrivial zeros. Thus their contribution is
$O_{P,u}(N\exp(-c'_P\sqrt{\log N}))$. The usual truncation
error at half-integral endpoints is
$O_P((1+N/T)\log^{O(1)}(3+NT+|b|))$, taking the height
away from zeros by an inverse power of the logarithm.
Indeed the logarithmic derivative coefficients at a rational
prime power are bounded by twice the logarithm of the prime
and vanish at other integers. The pole gives the term for
the trivial character. Prime powers of exponent at least two
and prime ideals of degree two together contribute
$O_P(\sqrt N L^2)$. Partial summation gives
\eqref{eq:primeideal}.
\end{proof}

\section{One sieve for all the cells}\label{sec:partitions}

Here is the step that permits the number of cells to grow.
For the moment use all $N<k\le2N$ with $(k,2A\Delta q)=1$
and their roots $0\le n<k$. Define $a(k,n)$ as in
Theorem~\ref{th:cells} with $k$ replacing $p$. Assign numbers
$\sigma_{a,I,r}$ of modulus at most one to all cells. At
such a root consider
\begin{equation}\label{eq:dual}
 \sum_{I,r}\sigma_{a(k,n),I,r}
       \left(\ind_{\{n/k\in I,\ n\equiv r\bmod q\}}-|I|/q\right).
\end{equation}
Its modulus is at most two. We want estimates for the sum on
primes that do not depend on the assignment. Put
$\Bstar=YL$ and $\ell=\log\Bstar$.

\begin{lem}\label{lem:cellsmooth}
There is a sequence $w_\sigma$ satisfying
\eqref{eq:sI}, \eqref{eq:sII} and $|w_\sigma(k)|\le2\rho(k)$
with the following property. For $\Bstar\le N^\delta$, $\delta$
sufficiently small, the sum over $k$ of the absolute difference
between $w_\sigma(k)$ and the sum of \eqref{eq:dual} over the
roots is $O_P(N L^{-4})$. Both sequences vanish outside
the allowed moduli.
\end{lem}

\begin{proof}
Let $\lambda_0=\Bstar^{-10}$. Convolve each of the three
partitions using a common nonnegative smooth kernel for all
intervals in that partition, supported within $\lambda_0$
of zero and of integral one. For the
coordinate $k/N$ and the coordinate $n/k$ multiply also by
a smooth cutoff between zero and one supported inside the
respective intervals $(1,2)$ and $(0,1)$, equal to one away
from endpoint strips of width $2\lambda_0$. Write the three
lists of functions as $F_i,V_j,G_I$. Each list consists
of nonnegative functions with sum at most one, and derivatives
of order $l$ bounded by $O_l(\Bstar^{10l})$.

Define $w_\sigma$ by summing on the roots and on all labels,
inserting the class and residue restrictions exactly and
replacing their interval restrictions by these functions.
More explicitly, for the label $a=(i,c,\calC,j)$ use the
factor
\[
  \ind_{\{k\equiv c\bmod q,\ \ra(k,n)\in\calC\}}
                      F_i(k/N)V_j(\vartheta(\ra(k,n)))
\]
and multiply by the sum in \eqref{eq:dual} with $G_I(n/k)$
in place of the arc indicator and $\int G_I$ in place of
$|I|$. The three sum bounds imply $|w_\sigma(k)|\le2\rho(k)$.

\subsect{Estimates before sieving}
Expand each $V_j$ in frequencies up to $\Bstar^v$. The
tail is uniformly $O(\Bstar^{20-v})$ by two integrations
by parts. There are at most $O_P(Y^5)$ choices of
$i,c,\calC,j,I,r$ in total, since $q\le Y$.
By Section~\ref{sec:ideals}, every retained term reduces
to \eqref{eq:residue} with bounded coefficients and
character frequency at most $\Bstar^v$. To prove either
input to given precision first choose $v$ large enough to
make the aggregate tail admissible. This is possible since
its absolute cost before the factor $\Bstar^{20-v}$ is
$O_P(Y^5\sum_{k\le2N}\tau(k)^C)$ for a fixed $C$. Then
apply Lemma~\ref{lem:inputs} with precision increased by
$v+O(1)$ powers of $\Bstar$. This proves both estimates
for $w_\sigma$.

\subsect{Removing the transitions}
On roots outside all boundary strips the only error is in
the integrals of the $G_I$, at most $O(Y\lambda_0)$ in total
per root. By \eqref{eq:rhosum} below there are $O_P(N)$
roots. Its proof is independent of the sieve. At every
other root the cost is at most four, so it suffices to
count the roots in the strips, including all integer moduli.

For $k/N$ there are $O(Y(\lambda_0 N+1))$ possible integers.
By \eqref{eq:rhosum} applied at both endpoints of each
strip the root count is $O_P(Y(\lambda_0 N+\sqrt N L))$.
For the angular strips use the first columns in
\eqref{eq:column}. On the support of $\eta_Q$ they lie in
a region of diameter $O_P(\sqrt N)$. Each strip has area
$O_P(\lambda_0 N)$ and boundary length $O_P(\sqrt N)$.
Indeed on a fixed reduced period the angular variable is a
linear angle after a fixed linear change in the imaginary
case and a logarithmic ratio bounded away from the null
directions in the real case. In the latter coordinates
$Q(v)$ is a product and the ratio stays in a fixed compact
subinterval of $(0,\infty)$. A translate of a sector may
split into a bounded number of pieces. Each primitive first
column allows only boundedly many second columns since
they differ by integral multiples of the first and $s$ is
bounded. Counting unit squares meeting these regions costs
$O_P(Y(\lambda_0 N+\sqrt N))$.

Finally cover each endpoint in $n/k$ by a smooth periodic
majorant of width $O(\lambda_0)$ with derivatives as above,
and use a fixed smooth majorant of the dyadic range in $k/N$.
The proof of \eqref{eq:i} applies on a fixed enlargement,
say $[1/2,3]$. Subtract the integral of each periodic
majorant and apply that estimate for $d=1$, $\Xi=1$.
Restoring the integral gives
\[
           O_P(Y\lambda_0 N + N^{3/4}\Bstar^{O(1)})
\]
for the total. Taking $\delta$ small after all the fixed
exponents proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cells}]
If $\Bstar>N^\delta$ the assertion follows from the total
number of pairs, at cost depending on $\delta$. Otherwise
apply Corollary~\ref{cor:sieve} once to $w_\sigma$. Its
pointwise bound on a product of at most three primes is
$16$ since we excluded the bad moduli. Thus
\[
                          \sum_p w_\sigma(p)\ll N\ell/L^2 .
\]
This is where we save the number of cells. Sieving the
individual summands and adding the errors would pay for the
same exceptional products many times. All primes in this
range are coprime to $2A\Delta q$ for $N$ large. Restore
\eqref{eq:dual} by the lemma and take $\sigma$ to be the
sign of each difference in \eqref{eq:cells}.
\end{proof}

\section{The count in a rectangle}\label{sec:primes}

We deduce Theorem~\ref{th:prime}. Apply
Theorem~\ref{th:cells} with $q=1$ and partitions into an arc
and its complement. This reduces the count to $|I|$ times
the marginal in the class and sector, with error
$O_P(N\log L/L^2)$.

To evaluate the marginal, bound the indicator of $J$ from
below and above by smooth functions $V$ of values in $[0,1]$
and integrals $|J|+O(L^{-10})$. Convolve contracted and
expanded arcs with nonnegative bumps of radius $L^{-10}$,
using zero or one at the degenerate ends.
The derivatives of order $j$ cost $O_j(L^{10j})$.
Truncate the Fourier series at $L^{26}$ with a uniform
tail $O(L^{-6})$. The character expansion in
Section~\ref{sec:ideals} and Lemma~\ref{lem:primeideal}
with $A_0=32$ give
\[
  \sum_{N<p\le2N}
       \sum_{\substack{n\bmod p\\p\mid P(n)\\\ra(p,n)\in\calC}}
                         V(\vartheta(\ra(p,n)))
   =\frac{\int_{\TT} V}{h^+}\int_N^{2N}\frac{\dd t}{\log t}
                            +O_P(N L^{-3}).
\]
Only the zero frequency and the trivial class character
contribute to the main term. This gives \eqref{eq:prime}.
For arbitrary endpoint conventions one can use the same
enclosures for $I$ or note that a given $n/p$ has at most
one large prime denominator in lowest terms, since
$P(0)\ne0$.

\subsect{An interval moving with the prime}
The sum over cells in \eqref{eq:cells} avoids a loss when a
boundary moves. A convenient example uses the polynomial
values themselves. Write
\[
  \mathcal L(X)=\operatorname{lcm}_{1\le n\le X}|P(n)|,\qquad
  \mathcal R(X)=\prod_{p\mid\mathcal L(X)} p .
\]
Cilleruelo \cite[Theorem 1.1]{Cill} determined the coefficient
$B_P$ of $X$ in $\log\mathcal L(X)$ with remainder $o(X)$.
One may take the primitive part of $P$ for this coefficient.
For $x^2+1$, Ru\'e, \v Sarka and Zumalac\'arregui
\cite[Theorem 1.1]{RSZ} obtained $O_\eta(X/(\log X)^\eta)$
for every $\eta<4/9$. See also Tao \cite[Theorem 1.3]{LT}
for a related moving interval in a pair count. The leading
term for $\log\mathcal R(X)$ in degree two follows from
Sah \cite[Theorem 1.4]{Sah}.

\begin{cor}\label{cor:lcm}
For either sign of the discriminant and
$\mathcal H=\mathcal L$ or $\mathcal R$,
\[
  \log\mathcal H(X)=X\log X+B_P X+
                  O_P\left(\frac{X\log\log X}{\log X}\right).
\]
\end{cor}

\begin{proof}
Take $X$ an integer, $L=\log(2X)$ and fix $K>2A+|B|+2$.
On a subinterval of $N<p\le2N$, $X/(2L^2)\le N\le KX$,
consider an arc $J_p$ or an intersection of two arcs for
each class of $p$ modulo a fixed $q$. Suppose the directed arcs have lengths and endpoints
that are Lipschitz functions of $p/N$ with constant $O_P(L^2)$
on $O_P(L^2)$ pieces, splitting wherever an arc jumps from
empty to full or conversely. Then
\begin{equation}\label{eq:movingprime}
 \sum_p\log p\left(
    \sum_{\substack{0\le r<p\\p\mid P(r)}}\ind_{J_p}(r/p)
                             -\rho(p)|J_p|\right)
                       \ll_{P,q} N\log L/L .
\end{equation}
Indeed use meshes of width at most $L^{-5}$ on both axes,
including all break points on the first, with $O_{P,q}(L^5)$
intervals. On each size interval in each residue class
sandwich the sets between unions of position intervals
differing in total length by $O_P(L^{-3})$. At break points
one can also discard one prime each. Use \eqref{eq:cells}
for the two unions, summing out all the unused coordinates.
The cost of the width is $O_P(N/L^4)$ before weighting.
Replacing $\log p$ by $\log N$ costs $O_P(N/L)$.

Put $A_d=\#\{1\le n\le X:d\mid P(n)\}$, $R_d=(A_d-1)_+$.
The logarithm of the product of the absolute values exceeds
$\log\mathcal L(X)$ by exactly
$\sum_{p,j\ge1}R_{p^j}\log p$, with $p$ prime. At primes
outside $2A\Delta C$ the same power $p^j$ dividing two
values with $n\ne m$ divides one of $n-m,A(n+m)+B$,
since divisibility of both by $p$ would give $p\mid\Delta$.
If the second expression is zero the indices are bounded.
Thus no such repeat occurs past $KX$ for large $X$.
At the finitely many excluded primes the cost past $KX$
is $O_P(L)$ by the bounded root counts at prime powers.

For $j\ge2$ count complete periods through $p^j\le KX$.
This gives a total of
\[
       X\sum_p\sum_{j\ge2}\frac{\rho(p^j)\log p}{p^j}
                                +O_P(\sqrt X L^2).
\]
There are $O_P(\sqrt X L)$ powers to consider and the
tail follows by geometric summation, splitting the primes at
$\sqrt{KX}$.

For $p\le X$ subtract $\ind_{\{\rho(p)>0\}}$ from $A_p$.
The error in replacing $A_p$ by $X\rho(p)/p$ is bounded.
Sum this bound up to $X/L^2$. Above it, the incomplete
period is the arc $(0,\{X/p\}]$ with braces denoting the
fractional part. Apply \eqref{eq:movingprime} dyadically,
splitting at the jumps of $\lfloor X/p\rfloor$. Thus
\begin{align*}
 \sum_{p\le X} R_p\log p
  &= X\sum_{p\le X}\frac{\rho(p)\log p}p
     -\sum_{\substack{p\le X\\\rho(p)>0}}\log p
                         +O_P(X\log L/L)\\
  &= X\log X+c_1 X+O_P(X\log L/L)
\end{align*}
by the prime number theorem in fixed progressions and
partial summation.

For $X<p\le KX$ a repeat costs one and requires both roots.
Choose $0\le j<A$ by $jp\equiv B\bmod A$. The other root
corresponding to $u=r/p$ has position
\[
                j/A-B/(Ap)-u\pmod1 .
\]
Hence $R_p$ is half the count of roots in $(0,X/p]$
intersected with its reflection under this map. Use
\eqref{eq:movingprime} with $q=A$. In the length one can
drop $-B/(Ap)$ at total cost $O_P(1)$. The resulting
length $H_j(X/p)$ is Lipschitz in $X/p$. Consequently
\[
   \sum_{X<p\le KX} R_p\log p
   = \tfrac12\sum_{X<p\le KX}\rho(p)\log p\, H_{j(p)}(X/p)
       +O_P(X\log L/L)=c_2 X+O_P(X\log L/L)
\]
by the same prime number theorem, since $j(p)$ and $\rho(p)$
are fixed on each admissible class of a fixed modulus.
The logarithm of the product is
$2X\log X+(\log A-2)X+O_P(L)$. This proves the formula for
$\mathcal L$ with the coefficient identified by uniqueness.

Finally, primes through $X^{2/3}$ cost $O_P(X^{2/3}L)$
in the difference of the two logarithms, since each prime costs $O_P(L)$.
For larger primes
with $p^2\mid P(n)$ put $P(n)=u p^2$.
Here $1\le u\ll_P X^{2/3}$ for large $X$ since any negative
values are fixed. The norm equation in
Section~\ref{sec:signs} gives $O_P(L)$ pairs per $u$.
This costs $O_P(X^{2/3}L^2)$ in all.
\end{proof}

\section{Multiplicative weights on the modulus}\label{sec:multi}

For the sign problem it is useful to have a version of the
prime sieve for weights that see every prime factor. The
following result only prescribes the values on primes and a
bound at higher powers.

\begin{prop}\label{prop:multi}
Let $g$ be multiplicative, with $|g(k)|\le \tau(k)^h$ for
fixed $h\ge0$ and $g(p)=a$ independent of $p$. Suppose $w$
satisfies \eqref{eq:sI}, \eqref{eq:sII} and
$|w(k)|\ll\rho(k)$. Then for $\Bstar\le N^\delta$ as in
Section~\ref{sec:sieve} and $\ell=\log\Bstar$,
\begin{equation}\label{eq:multi}
               \sum_k g(k)w(k)\ll N\ell^{2^h+1}/L^2 .
\end{equation}
\end{prop}

\begin{proof}
Choose $B_1$ large enough both for Lemma~\ref{lem:sieve}
and for the extra powers of $L$ in the first step below,
and then take $\delta$ sufficiently small. Use the same
thresholds in both steps. Write $k=uv$
where $u$ contains exactly the prime powers of $k$ at primes
at most $z$.

\subsect{A large product of small primes}
For $u\ge y$ take the prime factors of $u$ in decreasing
order with repetitions, stopping at the first product
$d\ge y$. With $p=P^-(d)$ and $k=dm$ the conditions are
\[
  y\le d\le yz,\quad P^+(d)\le z,\quad d/p<y,\quad
      q(m):=\max(\{1\}\cup\{q\le z:q\text{ prime},\ q\mid m\})
                                              \le p .
\]
They recover this unique split, also when the stopping prime
is repeated. If $q(m)<p$ we have $g(k)=g(d)g(m)$.
Separate the inequality as in Lemma~\ref{lem:sieve}.
For equality fix $i=v_p(d)$ and $j=v_{q(m)}(m)$, with
$q(m)>1$, in $O(L^2)$ possible ways. Then on the equality
\[
     g(k)=g(d/p^i)\,g(p^{i+j})\,g(m/q(m)^j).
\]
Attach the middle factor to $d$ at cost $O_h(L^h)$ and
separate the equality. This argument allows vanishing
values of $g$. Apply \eqref{eq:sII} with sufficiently many
spare logarithms. We obtain $O(N L^{-4})$ for this part.

\subsect{Few remaining prime factors}
If $u<y$ then $v>N/y>U^2$. Replace $g(v)$ by
\[
                    a+(a^2-a)\sum_{z<p\le U,\ p\mid v}1 .
\]
This is exact on primes and on products of two primes whose
smaller factor is at most $U$. Its total contribution with
$g(u)$ is $O(N L^{-4})$ by Lemma~\ref{lem:sieve}.
For the exceptions the counting argument of
Corollary~\ref{cor:sieve} applies at size $N/u$, with the
same $z,U$. Indeed all three large factors in a triple are
at most $2N/z^2$, and the exceptional smaller prime in a
pair lies between $U$ and $\sqrt{2N}$. These intervals use
$O_{B_1}(\ell)$ dyadic ranges. For fixed $u$ the error is
\[
                \ll \frac{N\ell}{u L^2}\tau(u)^h\rho(u)
\]
since $\rho(v)$ and $|g(v)|$ are bounded there and $(u,v)=1$.
Finally,
\[
   \sum_{u<y}\frac{\tau(u)^h\rho(u)}u
       \ll \exp\left(2^h\sum_{p\le y}\frac{\rho(p)}p\right)
       \ll (\log y)^{2^h}.
\]
For the last bound use $\rho(p)=1+\chi(p)$ away from the
fixed bad primes, with $\chi$ the primitive quadratic
character of $K_\Delta$, and the prime number theorem in
fixed progressions. Higher powers have a bounded total in
the logarithm. This proves \eqref{eq:multi}.
\end{proof}

\begin{cor}\label{cor:signedcells}
Use the observations in Theorem~\ref{th:cells} on all integer
moduli $N<k\le2N$ coprime to $2A\Delta q$. One may add both
$\lambda(k)$ and $\mu(k)$ to the label. With counts taken
over this new set of pairs one has
\[
       \sum_{a,I,r}\abs{M_{a,I,r}-\frac{|I|}{q}M_a}
           \ll_P N\left(\frac{\log(Y\log N)}{\log N}\right)^2 .
\]
\end{cor}

\begin{proof}
For large $\Bstar>N^\delta$ use the trivial bound $O_P(N)$
from \eqref{eq:rhosum}. For smaller $\Bstar$ the indicator
of either Liouville sign and either squarefree status is a
linear combination with bounded coefficients of
$1,\lambda,\mu^2,\mu$, since $\lambda\mu^2=\mu$.
Each has constant prime value and modulus at most one.
These indicators suffice to recover both labels. Apply
Proposition~\ref{prop:multi} with $h=0$ to the sequence of
Lemma~\ref{lem:cellsmooth} separately for the four possible
label pairs, choosing the signs of the discrepancies in
each case. The smoothing cost is admissible also with these
weights.
\end{proof}

The right side is measured on the scale $N$. The mass left
by the coprimality condition may depend on $q$.

\section{A cutoff at the square root of the value}\label{sec:moving}

Let $\mathcal I\subset[X,2X]$ be an interval. For each
positive $k$ put
\[
  \mathcal I_k=\{n\in\mathcal I:k\le\sqrt{P(n)}\},\qquad
  w_*(k)=\sum_{n\in\mathcal I_k}\ind_{k\mid P(n)}
                    -|\mathcal I_k|_\Z\,\rho(k)/k .
\]
For large $X$ the set $\mathcal I_k$ is an interval. In
particular $|w_*(k)|\le\rho(k)$, regardless of the number
of periods in the count.

\begin{thm}\label{th:divisor}
With $g,h$ as in Proposition~\ref{prop:multi},
\begin{equation}\label{eq:moving}
        \sum_k g(k) w_*(k)
              \ll_{P,h} X\frac{(\log\log X)^{2^h+1}}{(\log X)^2}.
\end{equation}
\end{thm}

\begin{proof}
A dyadic block $N<k\le2N$ can contribute only for $N\ll_P X$.
We may discard $N<X/(\log X)^{C_0}$ by $|w_*|\le\rho$
and divisor moments, with $C_0$ sufficiently large in terms
of $P,h$. On the remaining blocks apply
Proposition~\ref{prop:multi} to the restriction of $w_*$.
We verify both inputs, keeping $C_0$ fixed.

Use smooth transitions of width $\delta=L^{-E}$ for the
conditions on $k/N,n/X,k/\sqrt{P(n)}$ on the dyadic block.
For the first variable the smoothed function is supported in
$[1,2]$ with the transition inside. For the other two use
bounded smooth cutoffs, supported with $n/X\in[1/2,3]$.
Take $E$ large in terms of the precisions and divisor
exponents in the two inputs. Call the product $V(k,n)$.
Form the periodic test, for $k=Nu$ real,
\begin{equation}\label{eq:periodic}
      W(u,t)=\sum_{j\in\Z} V(k,k(t+j))
                           -\frac1k\int_{\R} V(k,v)\dd v.
\end{equation}
It has mean zero and $C^8$ norm bounded by a fixed power of
$L$. Indeed $X/N\ll L^{C_0}$, so for $0\le t\le1$ there
are $O(1+X/N)$ terms and the indices have this same bound.
On the relevant range the ratio $k/\sqrt{P(n)}$ has bounded
derivatives in $k/N,n/X$. Lemma~\ref{lem:inputs} with
$\Xi=1$ applies to the resulting smooth difference.

To check the effect of the transitions, fix a power of
$\tau(k)$ covering the sum of absolute coefficients at each
$k$ in either input. For both inputs such a power exists by
counting factorizations. Replacing the count of integers in
the reference by interval length costs
$O(\rho(k)/k)$ before this weight. In the actual count and
the continuous reference use nonnegative smooth majorants of
the boundary strips with transitions of comparable width.
They can extend slightly past the block, since we only need
an unweighted upper bound to start. For these enlarged
supports the proof of Theorem~\ref{th:i} with $d=1$ applies
unchanged on $1/2\le u\le3$.

The strips from the $n$ interval and the moving square root
have length $O_P(\delta X)$ in $n$ at each $k$. For the
moving strip this follows from the positive lower bound for
the derivative of $\sqrt{P(n)}$. The two $k$ strips contain
$O(\delta N+1)$ integers. Consequently the entire continuous
reference on these strips is $\ll N L^{C_0+O_P(1)}\delta^{1/2}$
by Cauchy and the second moment bound for $\rho$.
The actual count differs from this reference by
$O(N^{3/4}L^{O_{E,C_0,P}(1)})$ by \eqref{eq:periodic}
and \eqref{eq:i}. Finally use Cauchy to insert the prescribed
weight. Its squared moment against the full count or reference
is at most $N L^{O(1)}$ independently of $E$, since the count
at $k$ is $O((1+X/k)\rho(k))$. Choosing $E$ first and
$B_0$ in \eqref{eq:sI}, \eqref{eq:sII} afterwards proves the
inputs. Now sum \eqref{eq:multi} over the blocks with $\Bstar=L$, using
$\sum N\ll_P X$.
\end{proof}

\section{Three divisors and the sign of a value}\label{sec:signs}

For $f=\lambda$ or $\mu$ put $g=f*\mu$ with Dirichlet
convolution. Thus $g(p)=-2$ and $|g|\le\tau$.
For $v>1$ expand $f=f*\ind*\mu$ with $\ind$ here the
constant one function. In a factorisation $abc=v$ at most
one factor can exceed $\sqrt v$. The term with $a>\sqrt v$
is $f(v)$ by $\ind*\mu=\delta_1$. With $b>\sqrt v$ the
term is $\sum_{k\mid v,\,k<\sqrt v}g(k)$. With $c>\sqrt v$
it is $f(v)-E_f(v)$ where
\[
   E_\mu(v)=0,\qquad
   E_\lambda(v)=\sum_{\substack{s^2\mid v\\s^2\ge\sqrt v}}
                              \mu(v/s^2).
\]
Indeed $\lambda*\ind$ is the indicator of the squares and
$\mu$ convolved with that indicator is $\lambda$.
It follows that
\begin{equation}\label{eq:conv}
    f(v)+T_f(v)=E_f(v)-\sum_{\substack{k\mid v\\ k<\sqrt v}}g(k).
\end{equation}

\subsect{Squares}
Summed over $v=P(n)$ the absolute square remainder is
$O_{P,\eps}(X^{2/3+\eps})$. For $s\gg_P\sqrt X$ through
$X^{2/3}$ sum $\rho(s^2)(1+X/s^2)$. Above this write
$P(n)=u s^2$, so $u\ll_P X^{2/3}$ and
\[
                    (2An+B)^2-4Au s^2=\Delta.
\]
There are $O_P(\log(2X))$ solutions for each $u$. If $4Au$
is square, factor the difference of squares. Otherwise
$2An+B+s\sqrt{4Au}$ generates an ideal dividing $(\Delta)$
in the real quadratic field in question. There are boundedly
many such ideals uniformly in the field. The absolute values
of both embeddings lie between $c_P/X$ and $C_P X$.
Generators of the same ideal differ by units, whose distinct
absolute values are separated by a factor at least
$(1+\sqrt5)/2$ by the trace and norm. This proves the bound.
The case $u=1$ also allows $k<\sqrt v$ to be replaced by
$k\le\sqrt v$ at negligible cost.

\subsect{The continuous density}
For each $B_0>0$ one has
\begin{equation}\label{eq:zero}
        \sum_{k\le Y}\frac{g(k)\rho(k)}k
                  \ll_{P,B_0} (\log(2Y))^{-B_0}.
\end{equation}
Indeed the series for $g(k)\rho(k)$ is
\[
                \frac{D(s)}{\zeta(s)^2 L(s,\chi)^2}
\]
with $\chi$ as in Proposition~\ref{prop:multi}. The degree one
terms agree away from finitely many places and the coefficients
of $D$ are absolutely summable with weight $k^{-3/4}$.
At the bad primes use the bounded root counts and
$|g(p^j)|\le j+1$. The coefficients of the reciprocal
product are the convolution of two copies of $\mu$ and two
of $\mu\chi$. Their ordinary partial sums are
$O_{P,B_0}(Y(\log(2Y))^{-B_0})$. In a dyadic interval of
the product choose the largest of the four factors, breaking
ties in order. With the others fixed this factor runs in
an interval above a constant times the fourth root of the
scale. The fixed-modulus prime number theorem for the two
M\"obius weights \cite{IK} gives any logarithmic saving
and the other harmonic sums cost at most three logarithms.
Summing dyadically and convolving with $D$, split at
$\sqrt Y$ in the latter variable, preserves this estimate.
The harmonic sum converges to the value zero at one, by
partial summation. Its tail gives \eqref{eq:zero}.

Apply Theorem~\ref{th:divisor} with $h=1$ to the last sum
in \eqref{eq:conv}. Its reference term, summed first at each
$n$, is negligible by \eqref{eq:zero} with $Y=\sqrt{P(n)}$.
This proves Theorem~\ref{th:sign}.

\section{When the modulus exceeds the root scale}\label{sec:complement}

In \eqref{eq:directweight} the modulus and the range of $n$
were comparable. We give a version of the prescribed-divisor
estimate for a larger modulus. In this range the real integral
on a progression depends on which divisor is used to form
the progression. This distinction matters at the upper end.

Let $X\le K\le X^2$, $1\le D\le\sqrt X$, and $W$ be smooth
with support in a fixed compact subset of $(0,\infty)^2$.
Put $L=\log(2X)$, $J=K/X$, $R=X^2/K=X/J$ and
\begin{align*}
 A_d&=\sum_{d\mid k}\sum_{n\in\Z,\ k\mid P(n)}W(k/K,n/X),\\
 B_d&=\sum_{r\ge1}\frac{\rho(rd)}{rd}
           \int_\R W(P(t)/(rK),t/X)\dd t,\\
 C_d&=\sum_{d\mid k}\frac{\rho(k)}k
           \int_\R W(k/K,t/X)\dd t .
\end{align*}
The $k$ sums are over positive multiples of $d$.

\begin{thm}\label{th:long}
For fixed $h\ge0$ one has
\begin{align}
  \sum_{d\le D}\tau(d)^h |A_d-B_d|
      &\ll \norm{W}_{C^{16}} L^{O(1)}
             \sqrt X\,D(1+X/D^2)^{1/4},                        \label{eq:AB}\\
  \sum_{d\le D}\tau(d)^h |B_d-C_d|
      &\ll \norm{W}_{C^1} L^{O(1)}
                       \left(\sqrt K+X\sqrt{D/K}\right).
                                                                  \label{eq:BC}
\end{align}
\end{thm}

\subsect{Changing the divisor}
Use the bases of Section~\ref{sec:forms} for $r=P(n)/k$,
so $s=[v,z]_Q/(2Ar)$, $n_u=r(s+u)-B/(2A)$. Put
\[
 F_u(g)=\eta_Q(v)\omega_0(s)W(P(n_u)/(rK),n_u/X).
\]
Write $b_d(\gamma,j)=\ind_{\{Ad\mid Q(\gamma v_j)\}}$
and let $c_d$ be the average over $j\bmod d$. Then
\begin{equation}\label{eq:complement}
 A_d-B_d=\sum_Q\sum_{\gamma\in\Gamma}E_Q(\gamma)
      \left(\sum_{j\in\Z}b_d(\gamma,j)F_j(\gamma)
             -c_d(\gamma)\int_\R F_u(\gamma)\dd u\right).
\end{equation}
For the sum, each lift of the root used as the origin of
the progression gives the same count in $j$, and the two
partitions give total multiplicity one. For the integral
put $t=n_u$, so $\dd u=\dd t/r$. The centres are unchanged
under the integral changes of origin and sum over the roots
of $r$ to $\rho(rd)/d$, by \eqref{eq:liftaverage} with
unit labels.

The constant term of \eqref{eq:kernel} vanishes after taking
the difference in \eqref{eq:complement}. Indeed the finite
average of $E_Q b_d(\cdot,j)$ is independent of $j$, by
the shear of step $Aj$, and is the average of $E_Q c_d$.
For the real integral, changing $z$ to $z+Auv$ by right
translation replaces $\omega_0(s)$ by $\omega_0(s-u)$
and removes $u$ from the other factors. Its sum over integers
and its integral over the line both give one.

\subsect{Separating the index}
We have $r\asymp R$, $|v|,|z|\ll\sqrt R$ and $|u|\ll J$
on the support. In the coordinates $v/\sqrt R,z/\sqrt R,u/J$
all derivatives of total order at most $16$ cost
$O(\norm{W}_{C^{16}})$, since $r/R$ stays away from zero
and $RJ=X$. Expand $F_{J t}$ in a Fourier series on a fixed
interval of length $T_0$ containing the support in its
interior. Multiply by a fixed smooth cutoff $\psi$ equal
to one on the support and zero near and beyond the endpoints.
Then
\[
       F_u(g)=\sum_{b\in\Z}f_b(g)h_b(u/J),\qquad
       h_b(t)=\psi(t)e(bt/T_0),\qquad
       \Sz(f_b)\ll(1+|b|)^{-8}\norm{W}_{C^{16}} .
\]
Apply \eqref{eq:kernel} to the discrepancies at each
frequency. The cancellation of their constant terms is
only required in the full sum.

For $d\asymp D_0\le D$ use output $y_{Ad}$ and input
\begin{equation}\label{eq:oneinput}
 x_d=\sum_{j\in\Z}h_b(j/J)\delta_{[v_j]_{Ad}}
 -\frac{J}d\left(\int h_b\right)
                       \sum_{j\bmod d}\delta_{[v_j]_{Ad}},
\end{equation}
including the fixed condition $E_Q$ as in
Section~\ref{sec:centre}. Take $Z_2=D_0$.
When $J\le D_0$ take $Z_1=1+D_0/J$. By \eqref{eq:x}
the first term of \eqref{eq:oneinput} gives a sum of
returns with weights $\tau(d)^h$ bounded by $D_0 J L^{O(1)}$.
The second term has squared norm $O(J^2/D_0)$ and gives
the same bound by \eqref{eq:basicR}. Apply \eqref{eq:kernel}
to these two terms separately.

When $J>D_0$ use $Z_1=1$ and keep the difference. On each
class modulo $d$ its coefficient is a quadrature error bounded
by the variation of $h_b$, hence by $O(1+|b|)$. Its squared
norm is $O(D_0(1+|b|)^2)$. The preceding bound for the sum
of returns therefore holds with an extra $(1+|b|)^2$.
In both cases $R/(Z_1 Z_2)\le X/D_0^2$. By \eqref{eq:y}
and Cauchy over $d$, the total discrepancy on the block is
\[
 \ll \norm{W}_{C^{16}}L^{O(1)}\sqrt R\,D_0\sqrt J
             (1+X/D_0^2)^{1/4}\sum_b(1+|b|)^{-7}.
\]
This proves \eqref{eq:AB}.

\section{The cost of replacing the complementary mean}\label{sec:comparison}

Both means use the same summatory function. For $n^2+1$ see
also the comparison in Wu and Peng \cite[Lemma 3.1 and
Proposition 3.2]{WuPeng}, made in a divisor switch for
well-factorable weights. We give the elementary bound needed
for a fixed polynomial with either sign of the discriminant.

There is a constant $c(d)$ such that
\begin{equation}\label{eq:rhosum}
      \sum_{l\le Y}\rho(dl)
           =c(d)Y+O_P(\tau(d)^{O(1)}\sqrt Y\log(2Y)).
\end{equation}
If $\rho(d)=0$ this is immediate. Otherwise divide through
by $\rho(d)$ and factor $\zeta(s)L(s,\chi)$ from the Dirichlet
series, with $\chi$ as in Proposition~\ref{prop:multi}.
The residual factors at good primes outside $d$ are
$1-p^{-2s}$. At good primes of $d$, necessarily split,
they are $1-p^{-s}$. At each fixed bad prime the coefficients
are bounded uniformly in the exponent in $d$ by the bounds on
roots of prime powers. Consequently the remaining coefficients
in absolute value, weighted by $l^{-1/2}$ through $Y$,
sum to $O_P(\tau(d)^{O(1)}\log(2Y))$, by summing first over
squares at the good primes outside $d$. For $\zeta(s)L(s,\chi)$
itself the hyperbola method gives
$L(1,\chi)Y+O_P(\sqrt Y)$ by bounded character sums.
Convolve and sum the tail of the leading constant dyadically
to obtain \eqref{eq:rhosum}.

Apply this estimate at $r\asymp R$ in $B_d$ and at
$k/d\asymp K/d$ in $C_d$. In both cases for each fixed $t$
the main term is
\[
             \frac{c(d)}d \int_0^\infty W(u,t/X)\frac{\dd u}u .
\]
The two changes of variable are $u=P(t)/(rK)$ and $u=k/K$.
By partial summation the combined error after integration is
\[
       \ll \norm{W}_{C^1} L^{O(1)}
       \frac{X\tau(d)^{O(1)}}d
              \left(R^{-1/2}+(K/d)^{-1/2}\right).
\]
This gives \eqref{eq:BC} and completes Theorem~\ref{th:long}.

\subsect{The upper endpoint}
The term involving $\sqrt K$ cannot in general be omitted.
For clarity we compare with the range printed in
\cite[Theorem 1.4, p.~3]{GQ}, version 2. Take $a=h=D=1$
in that statement, $K=X^2$, and nonnegative smooth functions
$\psi_1,\psi_2$ of positive integrals supported in $(1,2)$
and $(1/4,1/2)$ respectively. Use $W(u,t)=\psi_1(u)\psi_2(t)$.
Then $0<n^2+1<X^2<k$ on the support. Thus $A_1=B_1=0$,
whereas
\[
       C_1\sim \frac{L(1,\chi_{-4})}{\zeta(2)}
          X\int\psi_2(t)\dd t\int\psi_1(u)\frac{\dd u}u .
\]
Here the Dirichlet series of $\rho$ is
$\zeta(s)L(s,\chi_{-4})/\zeta(2s)$, including its factor
at two. The stated bound there would be
$X^{1/2+\theta+o(1)}$ for a spectral exponent $\theta<1/2$.
The reduction by the complementary divisor at the beginning
of Section~5 of that version requires a comparison of the two
zero frequencies. In the example their difference is of order
$X$. For fixed $P$, $K\le X^{2-\eps}$ and
$D\le X^{1/2-\eps}$, both estimates of Theorem~\ref{th:long}
still give power savings. The endpoint example concerns the
full range of the auxiliary estimate and gives no objection
to the prime-factor applications at smaller moduli.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, writing the manuscript, checking the references
and carrying out internal reviews. The mathematical arguments
are proposed proofs. No part is claimed to have been verified
and understood by a human.

The accompanying file \texttt{QuadraticCut.lean} checks
\eqref{eq:conv} for both signs for every integer $v>1$
and several polynomial identities for the labels, discriminant
and shear. It was checked with Lean 4.35.0 and Mathlib
commit \texttt{56a005855ea1}. The spectral and sieve
estimates and the passage to asymptotics are outside that
formalisation.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{Cill}
J.~Cilleruelo, \emph{The least common multiple of a quadratic
sequence}, Compos. Math. \textbf{147} (2011), 1129--1150.
\doi{10.1112/S0010437X10005191}. Cited version \arp{1001.3438v1}.

\bibitem{Coleman}
M.~D.~Coleman, \emph{A zero-free region for the Hecke $L$-functions},
Mathematika \textbf{37} (1990), 287--304.
\doi{10.1112/S0025579300013000}.

\bibitem{DFI}
W.~Duke, J.~B.~Friedlander and H.~Iwaniec,
\emph{Equidistribution of roots of a quadratic congruence to
prime moduli}, Ann. of Math. (2) \textbf{141} (1995), 423--441.
\doi{10.2307/2118527}.

\bibitem{FordMay}
K.~Ford and J.~Maynard, \emph{On the theory of prime-producing sieves}.
\arp{2407.14368v1}.

\bibitem{GP}
L.~Grimmelt and J.~Merikoski,
\emph{Twisted correlations of the divisor function via discrete
averages of $\mathrm{SL}_2(\mathbb{R})$ Poincar\'e series}.
\arp{2404.08502v2}.

\bibitem{GK}
L.~Grimmelt and J.~Merikoski,
\emph{Weighted averages of $\mathrm{SL}_2(\mathbb{R})$ automorphic kernel,
Part I: non-oscillatory functions}. \arp{2505.00489v2}.

\bibitem{GQ}
L.~Grimmelt and J.~Merikoski,
\emph{On the greatest prime factor and uniform equidistribution
of quadratic polynomials}. \arp{2505.00493v2}.

\bibitem{Hejhal}
D.~A.~Hejhal, \emph{Roots of quadratic congruences and
eigenvalues of the non-Euclidean Laplacian},
in The Selberg Trace Formula and Related Topics,
Contemp. Math. \textbf{53} (1986), 277--339.
\doi{10.1090/conm/053/853563}.

\bibitem{Homma}
K.~Homma, \emph{On the discrepancy of uniformly distributed
roots of quadratic congruences}, J. Number Theory
\textbf{128} (2008), 500--508. \doi{10.1016/j.jnt.2007.09.003}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{Krishnan}
N.~Krishnan, \emph{Effective statistics for quadratic congruences}.
\arp{2612.12934v1}.

\bibitem{Lang}
S.~Lang, \emph{$\mathrm{SL}_2(\mathbb{R})$}, Springer, 1985.
\doi{10.1007/978-1-4612-5142-2}.

\bibitem{MW}
J.~Marklof and M.~Welsh, \emph{Fine-scale distribution of
roots of quadratic congruences}, Duke Math. J.
\textbf{172} (2023), 2303--2364.
\doi{10.1215/00127094-2022-0081}. Cited version \arp{2105.02854v3}.

\bibitem{MZ}
E.~Musicantov and S.~Zehavi,
\emph{Sectorial equidistribution of the roots of $x^2+1$ modulo primes},
Q. J. Math. \textbf{75} (2024), 563--611.
\doi{10.1093/qmath/haae011}. Cited version \arp{2112.07494v2}.

\bibitem{Neu}
J.~Neukirch, \emph{Algebraic Number Theory}, Springer, 1999.
\doi{10.1007/978-3-662-03983-0}.

\bibitem{Ngo}
H.~T.~Ngo, \emph{On roots of quadratic congruences},
Bull. Lond. Math. Soc. \textbf{56} (2024), 2886--2910.
\doi{10.1112/blms.13108}. Cited version \arp{2107.13301v1}.

\bibitem{RSZ}
J.~Ru\'e, P.~\v Sarka and A.~Zumalac\'arregui,
\emph{On the error term of the logarithm of the lcm of a
quadratic sequence}, J. Th\'eor. Nombres Bordeaux
\textbf{25} (2013), 457--470. \doi{10.5802/jtnb.843}.

\bibitem{Sah}
A.~Sah, \emph{An improved bound on the least common multiple
of polynomial sequences}, J. Th\'eor. Nombres Bordeaux
\textbf{32} (2020), 891--899. \doi{10.5802/jtnb.1146}.

\bibitem{Sel}
A.~Selberg, \emph{On the estimation of Fourier coefficients of modular forms},
Proc. Sympos. Pure Math. \textbf{8} (1965), 1--15.
\doi{10.1090/pspum/008/0182610}.

\bibitem{LT}
L.~Tao, \emph{Canonical bounded pair defects for roots of
quadratic congruences}, preprint, version 2 (2026).
\doi{10.5281/zenodo.22051718}.

\bibitem{Toth}
\'A.~T\'oth, \emph{Roots of quadratic congruences},
Int. Math. Res. Not. (2000), no.~14, 719--739.
\doi{10.1155/S1073792800000404}.

\bibitem{WuPeng}
P.~Wu and Q.~Peng,
\emph{Large prime factors and almost-prime values of $n^2+1$
via divisor switching and composite-detection sieves},
preprint, 11 December 2026. \doi{10.5281/zenodo.25060256}.

\end{thebibliography}
\end{document}